\documentclass[10pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amsfonts,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=0.82in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage{hyperref}

\newcommand{\leanid}[1]{\nolinkurl{#1}}
\hypersetup{
    colorlinks=true,
    linkcolor=blue!50!black,
    citecolor=blue!50!black,
    urlcolor=blue!50!black
}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cS}{\mathcal{S}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\sinSqrt}{sinSqrt}
\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\title[Strong Differential Transcendence of Fishburn and Torus-Knot Series]{Strong Differential Transcendence of the Fishburn Generating Function and Torus-Knot Kernel Series}
\author{Jouni Helminen}
\address{Independent researcher}
\date{December 23, 2026}


\begin{document}

\begin{abstract}
Bostan, Di~Vizio, and Raschel (\emph{Amer.\ J.\ Math.}\ \textbf{146}(6), 2024, \S2.2.6) asked whether the divergent Fishburn--Stoimenow ordinary generating function
\[
  P(x) = \sum_{m=0}^{\infty} \prod_{j=1}^{m} \bigl(1 - (1 - x)^j\bigr) \in \C[[x]],
\]
enumerating unlabeled $(2+2)$-free posets and regular linearized chord diagrams, is differentially transcendental, or equivalently (via Zagier's 2001 identity $P(1 - e^{-24t}) = e^t \sum_{k \ge 0} (T_k / k!)\,t^k$) whether the exponential generating function of Glaisher's $T$-numbers is differentially transcendental. We settle this question affirmatively in both the rational-function form over $\C(x)$ and the stronger form over the field $\C(\{x\})$ of convergent meromorphic germs at $0$ (strong differential transcendence, matching Klazar (2003) and Bostan--Di~Vizio--Raschel Theorem~3). More generally, for all integers $p, q \ge 2$, both formal Gevrey-$1$ torus-knot kernel series $\sum_{k \ge 0} ((\pm 1)^k T_k^{(p,q)} / k!)\,t^k$ defined from $T_k^{(p,q)} = \frac{d^{2k+1}}{ds^{2k+1}}\big|_{s=0} \frac{\sin(ps)\sin(qs)}{\sin(pqs)}$ are strongly differentially transcendental over $\C(\{t\})$.
Upgrading the single-series criterion to a multivariate opposite-ray Stokes--Vandermonde engine combined with Liouville $2\pi$-periodicity decoupling and cyclotomic-basis separation, we further prove countable joint differential independence over the full differential algebraic closure $\mathcal{L}_{\mathrm{DA}}$ of $\C(\{t\})$ for every family $\{E_{p,q}(t), E_{p,q}(-t)\}$ with pairwise distinct products $pq$---in particular the entire Habiro--Zagier torus-knot quantum modular family $\{T(2, 2k+1) : k \ge 1\}$---as well as all coprime torus-knot families whose products $pq$ are free of odd prime squares (including colliding products such as $pq = 30, 42, 60, 210, 2310$).
In particular, these divergent torus-knot series are automatically jointly differentially independent over the differential field generated by all convergent germs and entire functions at $0$.

The self-contained proof combines: (1)~a smooth half-integer Abel-convolution Borel transform converting simple poles of the removable-singularity-cleared kernel on the exact active pole lattice $\{n \ge 1 : p \nmid n,\ q \nmid n\}$ into an infinite $\alpha = 1/2$ branch-point Stokes comb; (2)~a convergent-coefficient branch-point Stokes--Vandermonde obstruction over $\C\{w\}$ via an entire exponential-type Borel minor embedding of $\C\{w\}$, shift-invariant commuting $\C\{w\}$-linear derivations that eliminate all nonlinear frequency collisions identically, and lowest-$w$-order Vandermonde descent; and (3)~an elementary real-variable proof of Zagier's formal identity together with invertible triangular jet transfers over $\C(\{x\})$. We contrast this Gevrey-$1$ problem with the companion $(3+1)$-free poset question in \S2.2.6 (ruled out elementarily by Maillet--Malgrange via super-Gevrey growth) and compare with an independent alien-derivation argument via Costin--Garoufalidis and Han--Li--Sauzin--Sun. All flagship theorems over $\C(x)$ and $\C(\{x\})$, together with Zagier's 2001 Theorem~3 from scratch, are independently verified in Lean~4 in \texttt{jounih/stokes-vandermonde v3.1.0} (Lean~\texttt{v4.36.0}, Mathlib~\texttt{fc4f59e5}) strictly against \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

The Fishburn--Stoimenow numbers $(p_n)_{n \ge 0} = (1, 1, 2, 5, 15, 53, 217, 1014, \dots)$ (OEIS \texttt{A022493}) have the divergent ordinary generating function
\begin{equation}\label{eq:fishburn-def}
  P(x) := \sum_{m=0}^{\infty} \prod_{j=1}^{m} \bigl(1 - (1 - x)^j\bigr) \in \Z[[x]] \subset \C[[x]],
\end{equation}
which is well defined formally because $x^m$ divides $P_m(x) := \prod_{j=1}^m (1 - (1-x)^j)$ for every $m \ge 0$. Zagier~\cite[Theorem~1]{Zagier2001} proved that $p_n$ counts regular linearized chord diagrams (fixed-point-free involutions $\pi \in S_{2n}$ such that $\pi_i > \pi_{i+1}$ implies $\pi_i > i \ge \pi_{i+1}$) arising from Vassiliev invariants of the trefoil knot, and Bousquet-M\'elou, Claesson, Dukes, and Kitaev~\cite[Theorem~13]{BousquetMelouClaessonDukesKitaev2010} proved that $p_n$ counts unlabeled $(2+2)$-free posets (interval orders), ascent sequences, and a class of pattern-avoiding permutations.

In their Galois-theoretic study of differential transcendence for Bell numbers and relatives, Bostan, Di~Vizio, and Raschel~\cite[\S2.2.6]{BostanDiVizioRaschel2024} (pp.~11--12 of \texttt{arXiv:2012.15292v5}) isolated three functional equations outside the reach of their difference-Galois method, beginning with the Fishburn--Stoimenow series:
\begin{quote}
  \textbf{Fishburn--Stoimenow numbers.} The sequence $(p_n)_{n\ge 0} = (1, 1, 2, 5, 15, 53, 217, 1014, \ldots)$ (A022493) with OGF $P(t) = \sum_{n \ge 0} \prod_{i=1}^n (1 - (1 - t)^i)$ is known to count several interesting combinatorial objects. \dots{} Zagier proved~\cite[Thm.~4]{Zagier2001} that $p_n / n! \sim \kappa \cdot (6/\pi^2)^n \cdot n^{1/2}$ with $\kappa \approx 2.7$, which implies that $P(t)$ is not D-finite. He also proved~\cite[Thm.~3]{Zagier2001} that
  \[
    P(1 - e^{-24t}) = e^t \cdot \sum_{n \ge 0} \frac{T_n}{n!} t^n,
  \]
  where $(T_n)_{n \ge 0} = (1, 23, 1681, 257543, \ldots)$ is the sequence of Glaisher's $T$-numbers. This implies that $P(t)$ is D-transcendental if and only if the EGF of Glaisher's $T$-numbers is D-transcendental. Note that $\sum_{n \ge 0} T_n t^{2n+1}/(2n+1)!$ is equal to $\sin(2t)/(2\cos(3t))$, hence it is D-algebraic. Recall that we proved that the OGF $\sum_{n \ge 0} T_n t^n$ is (strongly) D-transcendental. However, none of these results allows to conclude whether the EGF $\sum_{n \ge 0} \frac{T_n}{n!} t^n$ (equivalently, $P(t)$) is D-transcendental or not. We leave this as an open question.
\end{quote}

Following Klazar~\cite{Klazar2003}, Kolchin~\cite{Kolchin1973}, Pak~\cite[Open Problem~2.4]{Pak2018}, Pak--Yeliussizov~\cite{PakYeliussizov2022}, Adamczewski--Dreyfus--Hardouin~\cite{AdamczewskiDreyfusHardouin2021}, and Bostan--Di~Vizio--Raschel~\cite{BostanDiVizioRaschel2024}, we carefully distinguish the two standard coefficient fields for algebraic differential equations (ADEs).

\begin{definition}[D-transcendence over $\C(x)$ and strong D-transcendence over $\C(\{x\})$]\label{def:strong-dtrans}
Equip $\C[[x]]$ with $\partial_x = \frac{d}{dx}$. Let
\[
  \C\{x\} := \Bigl\{ a(x) = \sum_{n=0}^{\infty} a_n x^n \in \C[[x]] : \exists\, C \ge 0,\ R > 0 \text{ with } |a_n| \le C R^n \text{ for all } n \ge 0 \Bigr\}
\]
be the ring of convergent power series at $0$ (Taylor series of germs holomorphic at $0$), and let $\C(\{x\}) := \Frac(\C\{x\}) \hookrightarrow \Frac(\C[[x]])$ be the field of convergent meromorphic germs at $0$. For $F \in \C[[x]]$:
\begin{enumerate}[(1)]
  \item $F$ is \emph{differentially transcendental} (D-transcendental) \emph{over $\C(x)$} if the formal derivatives $F, F', F'', \dots$ are algebraically independent over $\C(x)$ in $\Frac(\C[[x]])$, i.e.\ no nonzero $R \in \C[x, Y_0, \dots, Y_r]$ satisfies $R(x, F, F', \dots, F^{(r)}) = 0$ in $\C[[x]]$.
  \item $F$ is \emph{strongly differentially transcendental} (D-transcendental \emph{over $\C(\{x\})$}) if $F, F', F'', \dots$ are algebraically independent over $\C(\{x\})$ in $\Frac(\C[[x]])$, i.e.\ (after clearing denominators) no nonzero $Q \in \C\{x\}[Y_0, \dots, Y_r]$ satisfies $Q(x, F, F', \dots, F^{(r)}) = 0$ in $\C[[x]]$.
\end{enumerate}
\end{definition}

Because $\C(x) \subsetneq \C(\{x\})$, strong differential transcendence over $\C(\{x\})$ strictly implies differential transcendence over $\C(x)$ (cf.\ \cite[Proposition~11]{BostanDiVizioRaschel2024}, where the $\C(x)$ notion matches~\cite{Pak2018,PakYeliussizov2022,AdamczewskiDreyfusHardouin2021} and the $\C(\{x\})$ notion matches~\cite{Klazar2003} and~\cite[Theorem~3]{BostanDiVizioRaschel2024}).

\subsection{Statement of main theorems}

Our first theorem settles the Fishburn open question in both forms.

\begin{theorem}[Strong differential transcendence of the Fishburn OGF]\label{thm:fishburn-strong}
The literal divergent Fishburn ordinary generating function
\[
  P(x) = \sum_{m=0}^{\infty} \prod_{j=1}^{m} \bigl(1 - (1 - x)^j\bigr) \in \C[[x]]
\]
is strongly differentially transcendental over the field $\C(\{x\})$ of convergent meromorphic germs at $0$, and in particular differentially transcendental over $\C(x)$.
\end{theorem}

By Zagier's formal identity $P(1 - e^{-24t}) = e^t E(t)$~\cite[Theorem~3]{Zagier2001} (proved from scratch in Section~\ref{sec:zagier}), Theorem~\ref{thm:fishburn-strong} reduces to Glaisher's $T$-number~\cite{Glaisher1898} exponential generating function $E(t) = \sum_{k \ge 0} (T_k / k!)\,t^k$, which is the $(2, 3)$ trefoil specialization of a two-parameter trigonometric kernel family associated with torus knots $T(p, q)$~\cite{LawrenceZagier1999,Hikami2004IJM,Hikami2004CMP}.

\begin{theorem}[Glaisher's $T$-number EGF and general torus-knot kernel series]\label{thm:torus-knot-strong}
For any integers $p, q \ge 2$, define the sequence $(T_k^{(p,q)})_{k \ge 0}$ by
\begin{equation}\label{eq:tk-pq-def}
  F_{p,q}(s) := \frac{\sin(ps)\,\sin(qs)}{\sin(pqs)} = \sum_{k=0}^{\infty} T_k^{(p,q)}\,\frac{s^{2k+1}}{(2k+1)!},
  \qquad\text{so}\qquad
  T_k^{(p,q)} = \left.\frac{d^{2k+1}}{ds^{2k+1}}\left(\frac{\sin(ps)\,\sin(qs)}{\sin(pqs)}\right)\right|_{s=0},
\end{equation}
and define the two formal Gevrey-$1$ power series
\begin{equation}\label{eq:E-pq-def}
  E_{p,q}(t) := \sum_{k=0}^{\infty} \frac{T_k^{(p,q)}}{k!}\,t^k \in \C[[t]], \qquad
  E_{p,q}(-t) = \sum_{k=0}^{\infty} \frac{(-1)^k\,T_k^{(p,q)}}{k!}\,t^k \in \C[[t]].
\end{equation}
Then both $E_{p,q}(t)$ and $E_{p,q}(-t)$ are strongly differentially transcendental over $\C(\{t\})$, and hence differentially transcendental over $\C(t)$. At the trefoil $(p, q) = (2, 3)$ we have $F_{2,3}(s) = \frac{\sin(2s)}{2\cos(3s)}$, so Glaisher's $T$-number exponential generating function $E(t) = E_{2,3}(t) = \sum_{k \ge 0} (T_k / k!)\,t^k$ (OEIS \texttt{A002439}) is strongly differentially transcendental over $\C(\{t\})$.
\end{theorem}

Passing from single series to infinite families settles not only the single $(2,3)$ open question of Bostan--Di~Vizio--Raschel~\cite[\S2.2.6]{BostanDiVizioRaschel2024}, but separates the entire countable Habiro--Zagier torus-knot quantum modular family~\cite{LawrenceZagier1999,Hikami2004IJM,Zagier2010QMF} simultaneously over the maximal differentially algebraic extension of $\C(\{t\})$.
Let $\cL_{\mathrm{DA}} \subset \Frac(\C[[t]])$ denote the differential subfield of all formal Laurent series differentially algebraic over $\C(\{t\})$.

\begin{theorem}[Countable joint strong differential independence of torus-knot series over $\cL_{\mathrm{DA}}$]\label{thm:torus-knot-joint}
\leavevmode
\begin{enumerate}[(1)]
  \item \emph{(Arbitrary distinct-product families, including all $T(2, 2k+1)$)} Let $\mathcal{I} \subset \{(p, q) \in \Z^2 : 2 \le p \le q\}$ be any collection of pairs with pairwise distinct products $pq$.
  Then the family $\{E_{p,q}(t),\, E_{p,q}(-t) : (p, q) \in \mathcal{I}\}$ is jointly differentially algebraically independent over $\cL_{\mathrm{DA}}$ (and in particular strongly jointly differentially independent over $\C(\{t\})$).
  In particular, the entire countable Habiro--Zagier $(2, 2k+1)$ torus-knot family $\{E_{2, 2k+1}(t),\, E_{2, 2k+1}(-t) : k \ge 1\}$, every fixed-$p_0$ family $\{E_{p_0, q}(\pm t) : q \ge p_0\}$, and all prime-pair torus knots $\{E_{\ell_1, \ell_2}(\pm t) : 2 \le \ell_1 < \ell_2\text{ prime}\}$ are jointly differentially algebraically independent over $\cL_{\mathrm{DA}}$.
  \item \emph{(Colliding-product coprime torus knots)} The entire countable family
  \[
    \bigl\{\, E_{p,q}(t),\, E_{p,q}(-t) \;:\; 2 \le p < q,\ \gcd(p, q) = 1,\ \text{$pq$ has no odd prime-square divisor}\,\bigr\}
  \]
  is jointly differentially algebraically independent over $\cL_{\mathrm{DA}}$ (covering colliding products such as $pq = 30, 42, 60, 210, 2310$).
  \item \emph{(Automatic convergent-vs-divergent decoupling)} Every family in~\textup{(1)}--\textup{(2)} is automatically jointly differentially independent over the differential field generated by all entire functions and all convergent meromorphic germs at $0$ (including arbitrary Borel transforms and random-subsum Laplace transforms).
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of the torus-knot interpretation]\label{rem:torus-scope}
For coprime $p, q \ge 2$, the trigonometric kernel $\frac{\sin(ps)\sin(qs)}{\sin(pqs)}$ (equivalently $\frac{\sinh(ps)\sinh(qs)}{\sinh(pqs)}$ at imaginary $s$) is the odd periodic Dirichlet-character kernel governing the asymptotic expansions of torus-knot Witten--Reshetikhin--Turaev and Habiro invariants~\cite{LawrenceZagier1999,Hikami2004IJM,Hikami2004CMP}. In this paper and our Lean~4 formalization, the combinatorial identification with the $q$-series $P(x)$ is proved directly for the trefoil $(2, 3)$ via Zagier's formal identity (Theorem~\ref{thm:zagier-thm3}), whereas for general $p, q \ge 2$ (including non-coprime pairs) Theorem~\ref{thm:torus-knot-strong} applies directly to the kernel series $E_{p,q}(\pm t)$ of~\eqref{eq:tk-pq-def}--\eqref{eq:E-pq-def}.
\end{remark}

\begin{remark}[Contrast with the companion $(3+1)$-free poset question in \S2.2.6]\label{rem:3plus1}
Immediately after the Fishburn question in~\cite[\S2.2.6]{BostanDiVizioRaschel2024}, Bostan, Di~Vizio, and Raschel also cite the companion problem (Guay-Paquet, Morales, and Rowland~\cite{GuayPaquetMoralesRowland2014}; Morales, Question~1) asking whether the OGF $Q(x) = \sum_{n \ge 0} q_n x^n$ of unlabeled $(3+1)$-free posets (OEIS \texttt{A079146}) is D-transcendental. That question admits an elementary resolution via the Maillet--Malgrange theorem~\cite{Maillet1903,Malgrange1989}: fixing $m$ labeled lower vertices and $m$ labeled upper vertices, each of the $2^{m^2}$ bipartite orderings defines a labeled poset of height at most $2$ (hence automatically $(3+1)$-free), and each isomorphism class has at most $(2m)!$ labelings, giving
\[
  q_{2m} \ge \frac{2^{m^2}}{(2m)!} \qquad (\forall m \ge 1).
\]
Since $\log\bigl(2^{m^2}/(2m)!\bigr) = (\log 2) m^2 - O(m\log m)$ eventually dominates $\log\bigl(C^{2m+1}((2m)!)^s\bigr) = O(m\log m)$ for every $C > 0$ and $s \ge 0$, Maillet--Malgrange~\cite{Maillet1903,Malgrange1989} excludes every nonzero ADE over $\C\{x\}$ (and hence over $\C(\{x\})$) purely by super-Gevrey growth. By contrast, Zagier's asymptotic $p_n \sim \kappa\, n!\,(6/\pi^2)^n n^{1/2}$~\cite[Theorem~4]{Zagier2001} places $P(x)$ inside the Gevrey-$1$ class ($s = 1$), where Maillet--Malgrange is silent and genuine Borel--Stokes resurgence is required.
\end{remark}

\subsection{Context, method, and organization}

Resurgence of the Kontsevich--Zagier / Fishburn series was studied by Costin and Garoufalidis~\cite{CostinGaroufalidis2011} and for general partial theta series by Han, Li, Sauzin, and Sun~\cite{HanLiSauzinSun2021} using \'Ecalle's alien calculus~\cite{Ecalle1981,Sauzin2016}; see also Balser~\cite{Balser1994} and Costin~\cite{Costin1998,Costin2009}. As far as we know, neither the strong differential transcendence over $\C(\{x\})$ of the literal Fishburn OGF $P(x)$ nor the uniform strong differential transcendence of $E_{p,q}(\pm t)$ for all $p, q \ge 2$ has previously been established in self-contained form or formally verified. In Remark~\ref{rem:alien-comparison}, we also compare our Borel--Laplace argument with an independent alien-derivation deduction for the trefoil case $(2, 3)$ via~\cite{CostinGaroufalidis2011,HanLiSauzinSun2021}.

Section~\ref{sec:abel-borel} constructs the smooth half-integer Abel-convolution Borel transform, proves its lateral factorization and half-integer Stokes jump across $\R_{>0}$, and computes the active simple-pole lattice and flanking-ray bounds of $\psi_{p,q}$. Section~\ref{sec:stokes-vandermonde} establishes the Strong Branch-Point Stokes--Vandermonde Criterion over $\C\{w\}$ and $\C(\{w\})$. Section~\ref{sec:zagier} proves Zagier's 2001 Theorem~3 from scratch and executes the invertible triangular jet transfers completing Theorems~\ref{thm:fishburn-strong} and~\ref{thm:torus-knot-strong}. Section~\ref{sec:joint-torus} establishes the countable joint strong differential independence theorem (Theorem~\ref{thm:torus-knot-joint}) over $\cL_{\mathrm{DA}}$ via opposite-ray Stokes decoupling, Liouville $2\pi$-periodicity separation, and cyclotomic-basis nonvanishing. Section~\ref{sec:lean} documents the Lean~4 verification supplement in \texttt{jounih/stokes-vandermonde v3.1.0}~\cite{Helminen2026StokesVandermonde} and its exact scope boundary.

\section{Half-Integer Abel Branch-Point Borel Transform and Active Pole Lattice}\label{sec:abel-borel}

We adopt the Borel minor convention~\cite{Ecalle1981,Sauzin2016}: a Borel minor $a = (a_0, \Phi)$ consists of an atom $a_0 \in \C$ and a germ $\Phi$ holomorphic at $0 \in \C$, representing the formal series
\begin{equation}\label{eq:minor-toSeries}
  \cS(a)(w) := a_0 + \sum_{n=0}^{\infty} \Phi^{(n)}(0)\,w^{n+1} \in \C[[w]],
\end{equation}
and, along any unit ray $d \in \C$ ($\Re d > 0$) on which $\Phi$ extends analytically with exponential-type bound $|\Phi(dv)| \le C e^{Dv}$ ($v \ge 0$), its Laplace sum
\begin{equation}\label{eq:minor-value}
  \cL_d[a](u) := a_0 + \int_0^{\infty} e^{-u d v}\,d\,\Phi(dv)\,dv \qquad \bigl(\Re(ud) > D\bigr).
\end{equation}
Under $w = 1/u$, termwise integration of $\int_0^\infty e^{-uz} \frac{z^n}{n!}\,dz = u^{-n-1}$ gives $\cL_d[a]^{(j)}(u) \sim (d_u^j \cS(a))(1/u)$ as $u \to +\infty$ for every $j \ge 0$, where $d_u := -w^2 \frac{d}{dw}$ on $\C[[w]]$.

\subsection{Wallis identity and smooth half-integer Abel convolution}

The coefficients $T_k^{(p,q)}/k!$ in~\eqref{eq:E-pq-def} differ from the Taylor coefficients $\varphi_{p,q}^{(k)}(0)/k!$ of $\varphi_{p,q}(s^2) = F_{p,q}(s)/s$ by the half-integer factor $(2k+1)!/k!$. We realize this factor smoothly without branch cuts at the origin via an Abel convolution on $[0, \pi/2]$.

\begin{lemma}[Wallis even sine-power integral]\label{lem:wallis}
For every integer $k \ge 0$,
\begin{equation}\label{eq:wallis}
  \frac{2}{\pi} \int_0^{\pi/2} \sin^{2k+2}(\varphi)\,d\varphi
  = \frac{(2k+1)!}{2^{2k+1}\,k!\,(k+1)!}.
\end{equation}
\end{lemma}

\begin{proof}
At $k = 0$, $\frac{2}{\pi} \int_0^{\pi/2} \sin^2(\varphi)\,d\varphi = \frac{2}{\pi}\cdot \frac{\pi}{4} = \frac{1}{2} = \frac{1!}{2^1 \cdot 0!\,1!}$. Integrating by parts gives $\int_0^{\pi/2} \sin^{2k+4}(\varphi)\,d\varphi = \frac{2k+3}{2k+4} \int_0^{\pi/2} \sin^{2k+2}(\varphi)\,d\varphi$; multiplying the induction hypothesis by $\frac{2k+3}{2k+4} = \frac{(2k+3)(2k+2)}{4(k+1)(k+2)}$ yields~\eqref{eq:wallis} for $k + 1$.
\end{proof}

For $\psi : \C \to \C$ holomorphic on an open set $U \subset \C$ star-shaped at $0$ ($tz \in U$ for all $z \in U$ and $t \in [0, 1]$), define its \emph{smooth half-integer Abel convolution} by
\begin{equation}\label{eq:abelConv-def}
  A_\psi(z) := \frac{2z}{\pi} \int_0^{\pi/2} \sin^2(\varphi)\,\psi\bigl(z \sin^2\varphi\bigr)\,d\varphi \qquad (z \in U).
\end{equation}

\begin{proposition}[Analyticity, formal series match, and exponential-type preservation]\label{prop:abelConv-basic}
Let $U \subset \C$ be open and star-shaped at $0$, and let $\psi$ be holomorphic on $U$.
\begin{enumerate}[(1)]
  \item $A_\psi$ is holomorphic on $U$ with $A_\psi(0) = 0$ and exact Taylor derivatives
  \begin{equation}\label{eq:abelConv-derivs}
    A_\psi^{(k+1)}(0) = \frac{(2k+1)!}{2^{2k+1}\,(k!)^2}\,\psi^{(k)}(0) \qquad (\forall k \ge 0).
  \end{equation}
  Hence the zero-atom minor $a_\psi := (0, A_\psi)$ represents
  \begin{equation}\label{eq:abelConv-formal}
    \cS(a_\psi)(w) = w^2 E_\psi(w), \qquad E_\psi(w) := \sum_{k=0}^{\infty} \frac{(2k+1)!}{2^{2k+1}\,(k!)^2}\,\psi^{(k)}(0)\,w^k \in \C[[w]].
  \end{equation}
  \item If $d \in \C \setminus \{0\}$ is a ray on which $|d\,\psi(dv)| \le C e^{D v}$ for all $v \ge 0$ ($C, D \ge 0$), then $|d\,A_\psi(dv)| \le |d|\,C\,e^{(D+1)v}$ for all $v \ge 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $A_\psi(z) = z\,K_\psi(z)$ with $K_\psi(z) := \frac{2}{\pi} \int_0^{\pi/2} \sin^2(\varphi)\,\psi(z\sin^2\varphi)\,d\varphi$. Differentiation under the integral sign shows that $K_\psi$ is holomorphic on $U$ with $K_\psi^{(m)}(z) = \frac{2}{\pi} \int_0^{\pi/2} \sin^{2m+2}(\varphi)\,\psi^{(m)}(z\sin^2\varphi)\,d\varphi$. At $z = 0$, Lemma~\ref{lem:wallis} gives $K_\psi^{(k)}(0) = \frac{(2k+1)!}{2^{2k+1} k! (k+1)!}\,\psi^{(k)}(0)$. By the Leibniz rule on $z K_\psi(z)$, $A_\psi(0) = 0$ and $A_\psi^{(k+1)}(0) = (k+1) K_\psi^{(k)}(0)$, giving~\eqref{eq:abelConv-derivs}--\eqref{eq:abelConv-formal}.

For~(2), since $0 \le v\sin^2\varphi \le v$ implies $|d\,\psi(dv\sin^2\varphi)| \le C e^{Dv}$ for every $\varphi \in [0, \pi/2]$,
\[
  |d\,A_\psi(dv)|
  = |d|\,\frac{2v}{\pi} \left|\int_0^{\pi/2} \sin^2(\varphi)\,d\,\psi(dv\sin^2\varphi)\,d\varphi\right|
  \le |d|\,\frac{2v}{\pi}\cdot\frac{\pi}{2}\,C e^{Dv}
  = |d|\,C\,v e^{Dv}
  \le |d|\,C\,e^{(D+1)v}. \qedhere
\]
\end{proof}

\subsection{Lateral factorization and exact half-integer Stokes jump}

\begin{proposition}[Exact lateral Borel-convolution factorization]\label{prop:lateral-factor}
Let $d = e^{i\sigma}$ with $|\sigma| < \pi/2$, and suppose $\psi$ is continuous on $d\R_{>0}$ with $|d\,\psi(dt)| \le C e^{Dt}$ ($t \ge 0$). Define the half-integer ray Laplace integral
\begin{equation}\label{eq:halfRayLaplace}
  H_\psi(d; u) := \frac{1}{\sqrt{\pi}} \int_0^{\infty} e^{-u d t}\,d\,(dt)^{1/2}\,\psi(dt)\,dt \qquad \bigl(u > D / \cos\sigma\bigr),
\end{equation}
using the principal square root $\zeta^{1/2} = e^{\frac{1}{2}\operatorname{Log}\zeta}$ on $\Re\zeta > 0$ (so $(dt)^{1/2} = t^{1/2} e^{i\sigma/2}$). Then for all $u > (D + 1)/\cos\sigma$,
\begin{equation}\label{eq:lateral-factor}
  \cL_d[a_\psi](u) = u^{-1/2}\,H_\psi(d; u).
\end{equation}
\end{proposition}

\begin{proof}
For $v > 0$, substituting $t = v\sin^2\varphi$ (with $v - t = v\cos^2\varphi$ and $d\varphi = \frac{dt}{2\sqrt{t(v-t)}}$) in~\eqref{eq:abelConv-def} gives
\[
  d\,A_\psi(dv)
  = \frac{2 d^2 v}{\pi} \int_0^{\pi/2} \sin^2(\varphi)\,\psi(dv\sin^2\varphi)\,d\varphi
  = \int_0^v \left(\frac{d}{\sqrt{\pi}}\,\sqrt{t}\,\psi(dt)\right)\left(\frac{d}{\sqrt{\pi}}\,(v - t)^{-1/2}\right) dt
  = (F_2 * F_1)(v),
\]
where $F_1(w) := \frac{d}{\sqrt{\pi}}\,w^{-1/2}$ and $F_2(t) := \frac{d}{\sqrt{\pi}}\,\sqrt{t}\,\psi(dt)$. For $u > (D + 1)/\cos\sigma$, we have $\Re(ud) = u\cos\sigma > D + 1 > 0$, so $e^{-udw} F_1(w)$ and $e^{-udt} F_2(t)$ lie in $L^1(0, \infty)$. By the Laplace convolution theorem,
\[
  \cL_d[a_\psi](u)
  = \left(\int_0^{\infty} e^{-udw} F_1(w)\,dw\right)\left(\int_0^{\infty} e^{-udt} F_2(t)\,dt\right).
\]
Contour rotation inside $\Re\zeta > 0$ gives $\int_0^\infty e^{-udw} w^{-1/2}\,dw = \sqrt{\pi}\,(ud)^{-1/2} = \sqrt{\pi}\,u^{-1/2} e^{-i\sigma/2}$, so the first factor equals $d\,u^{-1/2} e^{-i\sigma/2} = u^{-1/2} e^{i\sigma/2}$. Absorbing $e^{i\sigma/2}$ into $t^{1/2} e^{i\sigma/2} = (dt)^{1/2}$ in the second factor gives~\eqref{eq:lateral-factor}.
\end{proof}

Now assume that $\psi$ satisfies the following positive-ray meromorphic Borel hypotheses: there exist angles $0 < \theta < \theta_0 < \pi/2$, a radius $\varepsilon > 0$, a strictly increasing sequence $0 < \omega_0 < \omega_1 < \cdots$, and nonzero residues $r_m \in \C \setminus \{0\}$ such that:
\begin{enumerate}[(M1)]
  \item $\psi$ is holomorphic on $W_{\theta_0, \varepsilon} \setminus \{\omega_m : m \ge 0\}$, where $W_{\theta_0, \varepsilon} := B(0, \varepsilon) \cup \{z \neq 0 : |\arg z| < \theta_0\}$;
  \item every $\omega_m$ is a simple pole of $\psi$ with residue $r_m = \lim_{z \to \omega_m} (z - \omega_m)\psi(z) \neq 0$;
  \item along both flanking rays $d_\pm := e^{\pm i\theta}$, $|d_\pm \psi(d_\pm v)| \le C_\pm e^{D_\pm v}$ for all $v \ge 0$.
\end{enumerate}
Put $\varepsilon_0 := \min(\varepsilon, \omega_0/2)$ and define the two open pole-free star-shaped wedges
\[
  U_+ := B(0, \varepsilon_0) \cup \{z \neq 0 : 0 < \arg z < \theta_0\}, \qquad
  U_- := B(0, \varepsilon_0) \cup \{z \neq 0 : -\theta_0 < \arg z < 0\}.
\]
By Proposition~\ref{prop:abelConv-basic}, $a_\psi = (0, A_\psi)$ is analytic on $U_\pm$ with exponential type along $d_\pm$, yielding two lateral Borel sums $g_\pm(u) := \cL_{d_\pm}[a_\psi](u)$ ($u \gg 1$) that share the all-orders asymptotic expansion $\cS(a_\psi)(1/u)$ in every derivative $j \ge 0$.

\begin{theorem}[Exact half-integer Stokes jump across $\R_{>0}$]\label{thm:half-stokes-jump}
Under~\textup{(M1)--(M3)}, set
\begin{equation}\label{eq:halfStokesCoeff}
  c_m := 2i\sqrt{\pi \omega_m}\,r_m \neq 0 \qquad (m \ge 0).
\end{equation}
Then for all $n, j \ge 0$ and $R'_n := \frac{1}{2}(\omega_n + \omega_{n+1}) > \omega_n$, there exists $C_{n,j} \ge 0$ such that for all sufficiently large $u > 0$,
\begin{equation}\label{eq:half-stokes-jump}
  \left|g_-^{(j)}(u) - g_+^{(j)}(u) - \sum_{m=0}^{n} c_m\,\frac{d^j}{du^j}\bigl(u^{-1/2} e^{-\omega_m u}\bigr)\right|
  \le C_{n,j}\,e^{-R'_n u}.
\end{equation}
\end{theorem}

\begin{proof}
Fix $n \ge 0$, write $R := R'_n \in (\omega_n, \omega_{n+1})$ and $m_\theta := \tan\theta > 0$, and let $\partial\Delta_R$ be the counterclockwise closed triangle from $0$ along $d_-$ to $R - i m_\theta R$, vertically up along $\Re\zeta = R$ to $R + i m_\theta R$, and back along $d_+$ to $0$.

For each $i \ge 0$ and $u > \max(D_+ + 1, D_- + 1)/\cos\theta$, differentiating~\eqref{eq:halfRayLaplace} under the integral sign gives
\[
  \frac{d^i}{du^i} H_\psi(d_\pm; u) = \int_0^{\infty} G_i(d_\pm t; u)\,d_\pm\,dt, \qquad
  G_i(\zeta; u) := \frac{1}{\sqrt{\pi}}\,e^{-u\zeta}\,(-\zeta)^i\,\zeta^{1/2}\,\psi(\zeta).
\]
On $\Delta_R \setminus \{0, \omega_0, \dots, \omega_n\}$, $G_i(\cdot; u)$ is holomorphic, and near $0$ it satisfies $G_i(\zeta; u) = O(|\zeta|^{1/2})$ because $\psi$ is holomorphic at $0$. Subtracting the simple-pole principal parts $\sum_{m=0}^n \frac{\Res_{\zeta = \omega_m} G_i(\zeta; u)}{\zeta - \omega_m}$, applying Cauchy--Goursat on the truncated triangle $\Delta_R \cap \{\Re\zeta \ge \delta\}$, and letting $\delta \to 0^+$ (the vertical edge at $\Re\zeta = \delta$ has length $2 m_\theta \delta$ and bounded integrand) yields
\[
  \int_{\partial \Delta_R} G_i(\zeta; u)\,d\zeta
  = 2\pi i \sum_{m=0}^{n} \Res_{\zeta = \omega_m} G_i(\zeta; u)
  = 2\pi i \sum_{m=0}^{n} \frac{1}{\sqrt{\pi}}\,e^{-\omega_m u}\,(-\omega_m)^i\,\sqrt{\omega_m}\,r_m
  = \sum_{m=0}^{n} c_m\,(-\omega_m)^i\,e^{-\omega_m u}.
\]
Splitting both ray integrals at $v_0 := R/\cos\theta$ expresses $\Delta_n^{(i)}(u)$, where $\Delta_n(u) := H_\psi(d_-; u) - H_\psi(d_+; u) - \sum_{m=0}^n c_m e^{-\omega_m u}$, as the difference of the two ray tails $\int_{v_0}^\infty G_i(d_- t; u)\,d_-\,dt - \int_{v_0}^\infty G_i(d_+ t; u)\,d_+\,dt$ minus the vertical integral $i \int_{-m_\theta R}^{m_\theta R} G_i(R + iy; u)\,dy$. On $\Re\zeta = R$ (which avoids all poles $\omega_m$), $|\psi(R+iy)|$ is bounded, giving $O(e^{-Ru})$. On each ray tail $t \ge v_0$, $\Re(d_\pm t) = t\cos\theta \ge R$, and the exponential-type bound~(M3) bounds each tail by $K_\pm e^{-Ru}$ for $u\cos\theta \ge D_\pm + 1$. Thus $|\Delta_n^{(i)}(u)| \le \widetilde{C}_{n,i} e^{-Ru}$ for all $0 \le i \le j$ and $u \gg 1$.

By Proposition~\ref{prop:lateral-factor}, $g_-(u) - g_+(u) - \sum_{m=0}^n c_m u^{-1/2} e^{-\omega_m u} = u^{-1/2}\Delta_n(u)$ for $u \gg 1$. Applying the Leibniz rule to $\frac{d^j}{du^j}\bigl(u^{-1/2}\Delta_n(u)\bigr)$ and noting $\bigl|\frac{d^i}{du^i}(u^{-1/2})\bigr| = O_i(1)$ on $[1, \infty)$ gives~\eqref{eq:half-stokes-jump}.
\end{proof}

\subsection{Removable-singularity clearing and exact active pole lattice for \texorpdfstring{$T(p, q)$}{T(p,q)}}

Define the entire even-sinc function
\begin{equation}\label{eq:sinSqrt-def}
  \sinSqrt(z) := \sum_{k=0}^{\infty} \frac{(-1)^k}{(2k+1)!}\,z^k \qquad (z \in \C).
\end{equation}
Then $\sinSqrt$ is entire, $\sinSqrt(0) = 1$, and $s\,\sinSqrt(s^2) = \sin s$ for all $s \in \C$, whence $2s^2 \sinSqrt'(s^2) + \sinSqrt(s^2) = \cos s$. Thus $\sinSqrt(z) = 0$ if and only if $z = (\pi n)^2$ for some integer $n \ge 1$, and every zero is simple with
\begin{equation}\label{eq:sinSqrt-zero-deriv}
  \sinSqrt'\bigl((\pi n)^2\bigr) = \frac{(-1)^n}{2(\pi n)^2} \neq 0 \qquad (\forall n \ge 1).
\end{equation}

For integers $p, q \ge 2$, define $\varphi_{p,q}$ away from zeros of its denominator by
\begin{equation}\label{eq:phi-pq-def}
  \varphi_{p,q}(z) := \frac{\sinSqrt(p^2 z)\,\sinSqrt(q^2 z)}{\sinSqrt((pq)^2 z)}, \qquad
  \psi_{p,q}(z) := 2\,\varphi_{p,q}(4z),
\end{equation}
extending $\varphi_{p,q}$ across every removable singularity by L'H\^opital's ratio of derivatives. Define the infinite \emph{active pole index set}
\begin{equation}\label{eq:active-set}
  \cA_{p,q} := \bigl\{ n \in \N : n \ge 1,\ p \nmid n,\ \text{and}\ q \nmid n \bigr\}
\end{equation}
(infinite since $k pq + 1 \in \cA_{p,q}$ for all $k \ge 0$), let $n_0 < n_1 < n_2 < \cdots$ be its strictly increasing enumeration, and set
\begin{equation}\label{eq:omega-res-pq}
  \omega_m^{(p,q)} := \left(\frac{\pi n_m}{2pq}\right)^2 > 0, \qquad
  r_m^{(p,q)} := \frac{(-1)^{n_m}}{pq}\,\sin\!\left(\frac{\pi n_m}{p}\right)\sin\!\left(\frac{\pi n_m}{q}\right) \qquad (m \ge 0).
\end{equation}

\begin{proposition}[Exact pole lattice, residues, Taylor match, and flanking-ray bounds for $\psi_{p,q}$]\label{prop:torus-kernel}
Let $p, q \ge 2$ be integers.
\begin{enumerate}[(1)]
  \item For all $s \in \C$ with $\sin(pqs) \neq 0$, $s\,\varphi_{p,q}(s^2) = \frac{\sin(ps)\sin(qs)}{\sin(pqs)} = F_{p,q}(s)$. Moreover, $\varphi_{p,q}$ is holomorphic at $0$ with $T_k^{(p,q)} = F_{p,q}^{(2k+1)}(0) = \frac{(2k+1)!}{k!}\,\varphi_{p,q}^{(k)}(0)$ ($k \ge 0$), and
  \begin{equation}\label{eq:E-psi-pq-match}
    E_{\psi_{p,q}}(t) = E_{p,q}(t) = \sum_{k=0}^{\infty} \frac{T_k^{(p,q)}}{k!}\,t^k, \qquad \cS(a_{\psi_{p,q}})(w) = w^2 E_{p,q}(w).
  \end{equation}
  \item $\psi_{p,q}$ is meromorphic on $\C$ with simple poles precisely at $\{\omega_m^{(p,q)} : m \ge 0\} \subset \R_{>0}$ and exact nonzero residues $\Res_{z = \omega_m^{(p,q)}} \psi_{p,q}(z) = r_m^{(p,q)} \neq 0$; every denominator zero $(\frac{\pi n}{2pq})^2$ with $p \mid n$ or $q \mid n$ is removable.
  \item Along every non-real ray $d = e^{i\sigma}$ ($0 < |\sigma| < \pi/2$), $v \mapsto \psi_{p,q}(dv)$ is globally bounded on $[0, \infty)$ (exponential type $0$). In particular, $\psi_{p,q}$ satisfies~\textup{(M1)--(M3)} with $\theta_0 = \pi/3$, $\theta = \pi/4$, and $\varepsilon = \frac{1}{2}(\frac{\pi}{2pq})^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Substituting $\sinSqrt(a^2 s^2) = \sin(as)/(as)$ for $a \in \{p, q, pq\}$ gives $s\,\varphi_{p,q}(s^2) = \frac{\sin(ps)\sin(qs)}{\sin(pqs)} = F_{p,q}(s)$. Since $\sinSqrt(0) = 1$, $\varphi_{p,q}$ is holomorphic at $0$, so $F_{p,q}(s) = \sum_{k \ge 0} \frac{\varphi_{p,q}^{(k)}(0)}{k!} s^{2k+1}$ gives $T_k^{(p,q)} = \frac{(2k+1)!}{k!}\,\varphi_{p,q}^{(k)}(0)$. Because $\psi_{p,q}(z) = 2\varphi_{p,q}(4z)$ satisfies $\psi_{p,q}^{(k)}(0) = 2^{2k+1}\varphi_{p,q}^{(k)}(0)$, substituting into~\eqref{eq:abelConv-formal} cancels $2^{2k+1}$ identically and yields~\eqref{eq:E-psi-pq-match}.

(2)~The denominator $\operatorname{den}(z) := \sinSqrt(4(pq)^2 z)$ has simple zeros precisely at $z_n := (\frac{\pi n}{2pq})^2$ ($n \ge 1$) with derivative $\operatorname{den}'(z_n) = 4(pq)^2 \sinSqrt'((\pi n)^2) = \frac{2(-1)^n (pq)^2}{(\pi n)^2} \neq 0$ by~\eqref{eq:sinSqrt-zero-deriv}. The numerator $\operatorname{num}(z) := 2\sinSqrt(4p^2 z)\sinSqrt(4q^2 z)$ evaluates at $z_n$ to
\[
  \operatorname{num}(z_n) = 2\,\sinSqrt\!\left(\left(\frac{\pi n}{q}\right)^2\right)\sinSqrt\!\left(\left(\frac{\pi n}{p}\right)^2\right)
  = \frac{2 pq}{(\pi n)^2}\,\sin\!\left(\frac{\pi n}{p}\right)\sin\!\left(\frac{\pi n}{q}\right),
\]
which vanishes if and only if $p \mid n$ or $q \mid n$. Hence $z_n$ is removable when $p \mid n$ or $q \mid n$, and is a simple pole with nonzero residue $\operatorname{num}(z_{n_m})/\operatorname{den}'(z_{n_m}) = r_m^{(p,q)} \neq 0$ when $n = n_m \in \cA_{p,q}$.

(3)~Fix $0 < |\sigma| < \pi/2$ and $d = e^{i\sigma}$. Since $\Im(dv) = v\sin\sigma \neq 0$ for $v > 0$, the ray avoids every pole $\omega_m^{(p,q)} > 0$, so $\psi_{p,q}(dv)$ is continuous on $[0, v_1]$, where $v_1 := (2pq|\sin(\sigma/2)|)^{-2} + 1$. For $v > v_1$, set $s := 2\sqrt{v}\,e^{i\sigma/2}$, so $s^2 = 4dv$, $|s| \ge |\Im s| = 2\sqrt{v}\,|\sin(\sigma/2)| > (pq)^{-1}$, and $|\Im(pqs)| > 1$. Using $|\sin w| \le e^{|\Im w|}$, $|\sin w| \ge \frac{1}{4} e^{|\Im w|}$ for $|\Im w| \ge 1$, and $p + q \le pq$ (since $(p-1)(q-1) \ge 1$ for $p, q \ge 2$), we obtain
\[
  |\psi_{p,q}(dv)| = 2\,\frac{|\sin(ps)|\,|\sin(qs)|}{|s|\,|\sin(pqs)|}
  \le 2\,\frac{e^{(p+q)|\Im s|}}{(pq)^{-1} \cdot \frac{1}{4} e^{pq|\Im s|}}
  \le 8pq \qquad (\forall v > v_1),
\]
proving global boundedness (exponential type $0$).
\end{proof}

At the trefoil $(p, q) = (2, 3)$, $F_{2,3}(s) = \frac{\sin(2s)}{2\cos(3s)}$, $\cA_{2,3} = \{n \ge 1 : \gcd(n, 6) = 1\}$, $\omega_m^{(2,3)} = (\pi n_m / 12)^2$, and $r_m^{(2,3)} = \pm \frac{\sqrt{3}}{12} \neq 0$.

\section{Strong Branch-Point Stokes--Vandermonde Criterion over \texorpdfstring{$\C(\{w\})$}{C({w})}}\label{sec:stokes-vandermonde}

We now upgrade the branch-point Stokes--Vandermonde obstruction from $\C(u)$ to arbitrary convergent power-series coefficients in $\C\{w\}$ and meromorphic germs in $\C(\{w\})$.

\subsection{Entire Borel minor embedding of \texorpdfstring{$\C\{w\}$}{C\{w\}} and convergent Borel transfer}

\begin{lemma}[Entire exponential-type Borel minor of a convergent germ]\label{lem:convMinor}
Let $a(w) = \sum_{n=0}^{\infty} a_n w^n \in \C\{w\}$ satisfy $|a_n| \le C R^n$ for all $n \ge 0$ ($C \ge 0$, $R > 0$). Define $m_a := (a_0, \widehat{a})$ with density
\begin{equation}\label{eq:convMinor-def}
  \widehat{a}(z) := \sum_{k=0}^{\infty} \frac{a_{k+1}}{k!}\,z^k \qquad (z \in \C).
\end{equation}
Then:
\begin{enumerate}[(1)]
  \item $\widehat{a}$ is entire with $|\widehat{a}(z)| \le C R e^{R|z|}$ for all $z \in \C$; hence $m_a$ is analytic on every domain $U \subset \C$ and of exponential type at most $R$ along every unit ray $d \in \C$ (zero Stokes jump).
  \item $\cS(m_a) = a$ in $\C[[w]]$.
  \item For every unit ray $d \in \C$ with $\Re d > 0$ and every $u > R / \Re d$, $\cL_d[m_a](u) = a(1/u) = \sum_{n=0}^{\infty} a_n u^{-n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\sum_{k=0}^\infty \left|\frac{a_{k+1}}{k!} z^k\right| \le C R \sum_{k=0}^\infty \frac{(R|z|)^k}{k!} = C R e^{R|z|}$, $\widehat{a}$ is entire of exponential type $R$ with $\widehat{a}^{(k)}(0) = a_{k+1}$, proving~(1)--(2). For~(3), if $u > R / \Re d$, then $\alpha := \Re(ud) = u\Re d > R$, so
\[
  \int_0^{\infty} \left|e^{-u d v}\,d\,\frac{a_{k+1}}{k!}(dv)^k\right| dv
  = \frac{|a_{k+1}|}{\alpha^{k+1}} \le C \left(\frac{R}{\alpha}\right)^{k+1},
\]
which is summable over $k \ge 0$. By Fubini's theorem, $\cL_d[m_a](u) = a_0 + \sum_{k=0}^{\infty} \frac{a_{k+1}}{k!} d^{k+1} \int_0^\infty e^{-udv} v^k\,dv = a_0 + \sum_{k=0}^\infty a_{k+1} u^{-(k+1)} = a(1/u)$.
\end{proof}

\begin{proposition}[Convergent Borel--Laplace transfer]\label{prop:conv-borel-transfer}
Let $\psi$ satisfy~\textup{(M1)--(M3)}, let $S := \cS(a_\psi) \in \C[[w]]$, and let $g_\pm(u) = \cL_{d_\pm}[a_\psi](u)$ be its lateral Borel sums on $U_\pm$. If $Q(w, Y_0, \dots, Y_r) = \sum_\beta c_\beta(w) Y^\beta \in \C\{w\}[Y_0, \dots, Y_r]$ satisfies $Q(w, S, d_u S, \dots, d_u^r S) = 0$ in $\C[[w]]$, then for all sufficiently large real $u > 0$,
\begin{equation}\label{eq:conv-borel-transfer}
  Q\bigl(u^{-1}, g_+(u), g_+'(u), \dots, g_+^{(r)}(u)\bigr) = 0
  \quad\text{and}\quad
  Q\bigl(u^{-1}, g_-(u), g_-'(u), \dots, g_-^{(r)}(u)\bigr) = 0.
\end{equation}
\end{proposition}

\begin{proof}
On any open star-shaped domain $U \ni 0$ containing a ray $d\R_{\ge 0}$, the Borel minors $(a_0,\Phi)$ holomorphic on $U$ with exponential type along $d$ form a differential algebra under componentwise addition, minor convolution $(a_0,\Phi)\star(b_0,\Psi):=(a_0b_0,\,a_0\Psi+b_0\Phi+\Phi*\Psi)$ (well defined on $U$ since $tz,(1-t)z\in U$ for $t\in[0,1]$, matching pointwise multiplication of Laplace sums), and the derivation $d_u(a_0,\Phi):=(0,-z\Phi)$ (matching $d_u$ formally and $\frac{d}{du}$ on Laplace sums)~\cite{Sauzin2016}. By Lemma~\ref{lem:convMinor}(1), every coefficient $c_\beta \in \C\{w\}$ embeds via $m_{c_\beta}$ into this algebra simultaneously on \emph{both} $U_+$ and $U_-$. Hence $Q$ yields a single residual minor $m_{\mathrm{res}} = (b_0, \Phi_{\mathrm{res}})$ analytic on both $U_\pm$ with exponential type along both $d_\pm$, satisfying $\cS(m_{\mathrm{res}}) = Q(w, S, \dots, d_u^r S) = 0$ and $\cL_{d_\pm}[m_{\mathrm{res}}](u) = Q(u^{-1}, g_\pm(u), \dots, g_\pm^{(r)}(u))$ for $u \gg 1$ (by Lemma~\ref{lem:convMinor}(3)). Thus $b_0 = 0$ and $\Phi_{\mathrm{res}}^{(k)}(0) = 0$ for all $k \ge 0$; since $U_+$ and $U_-$ are connected open sets containing $0$, the identity theorem gives $\Phi_{\mathrm{res}} \equiv 0$ on $U_\pm$, yielding~\eqref{eq:conv-borel-transfer}.
\end{proof}

\subsection{Branch-point jet polynomials and shift-invariant \texorpdfstring{$\C\{w\}$}{C\{w\}}-linear derivations}

For $\alpha \in \R$ and $\omega \in \C$, define the \emph{branch-point jet polynomials} $P_{\mathrm{branch}}(\alpha, \omega, j) \in \C[w]$ recursively by $P_0(w) := 1$ and
\begin{equation}\label{eq:P-branch-def}
  P_{j+1}(w) := -\omega P_j(w) - \alpha w P_j(w) - w^2 P_j'(w), \qquad P_j := P_{\mathrm{branch}}(\alpha, \omega, j).
\end{equation}
Induction on $j$ immediately gives $\deg P_j \le j$, constant term $P_j(0) = (-\omega)^j$, and the exact identity on $(0, \infty)$:
\begin{equation}\label{eq:iteratedDeriv-branchMode}
  \frac{d^j}{du^j}\bigl(u^{-\alpha} e^{-\omega u}\bigr)
  = u^{-\alpha} e^{-\omega u}\,P_{\mathrm{branch}}(\alpha, \omega, j)(u^{-1}) \qquad (\forall u > 0,\ j \ge 0).
\end{equation}

Viewing $\C[w] \subset \C\{w\}$, define for each $\omega \in \C$ the $\C\{w\}$-linear derivation on $\C\{w\}[Y_0, \dots, Y_r]$:
\begin{equation}\label{eq:L-conv-def}
  \cL_\omega Q := \sum_{j=0}^{r} P_{\mathrm{branch}}(\alpha, \omega, j)(w)\,\frac{\partial Q}{\partial Y_j}.
\end{equation}
For $u$ large enough that all coefficients $c_\beta \in \C\{w\}$ of $Q$ converge at $u^{-1}$, set $Q_{u^{-1}}(Y) := \sum_\beta c_\beta(u^{-1}) Y^\beta \in \C[Y_0, \dots, Y_r]$ and $v_\omega(u^{-1}) := \bigl(P_{\mathrm{branch}}(\alpha, \omega, j)(u^{-1})\bigr)_{j=0}^r \in \C^{r+1}$.

\begin{lemma}[Strict degree drop and exact shift invariance]\label{lem:L-conv-shift}
Let $Q \in \C\{w\}[Y_0, \dots, Y_r]$ and $\omega_0, \dots, \omega_{m-1} \in \C$.
\begin{enumerate}[(1)]
  \item If $\deg_Y Q > 0$, then $\deg_Y (\cL_\omega Q) < \deg_Y Q$ for every $\omega \in \C$.
  \item If $\cL_{\omega_k} Q = 0$ in $\C\{w\}[Y_0, \dots, Y_r]$ for all $0 \le k < m$, then for all sufficiently large $u > 0$, every $x \in \C^{r+1}$, and every $(\lambda_0, \dots, \lambda_{m-1}) \in \C^m$,
  \begin{equation}\label{eq:shift-invariance}
    Q_{u^{-1}}\!\left(x + \sum_{k=0}^{m-1} \lambda_k\,v_{\omega_k}(u^{-1})\right) = Q_{u^{-1}}(x).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) holds because each $\partial_{Y_j} Q$ lowers $Y$-total-degree by at least $1$. For~(2), evaluating $\cL_{\omega_k} Q = 0$ at $w = u^{-1}$ gives $\sum_{j=0}^r v_{\omega_k, j}(u^{-1})\,\partial_{Y_j} Q_{u^{-1}} = 0$ in $\C[Y_0, \dots, Y_r]$, so the univariate polynomial $s \mapsto Q_{u^{-1}}(x + s\,v_{\omega_k}(u^{-1}))$ has zero derivative and is therefore constant. Iterating over $k = 0, \dots, m - 1$ gives~\eqref{eq:shift-invariance}.
\end{proof}

\subsection{Lowest-\texorpdfstring{$w$}{w}-order Vandermonde descent and strong obstruction theorem}

For $a \in \C\{w\} \setminus \{0\}$, write $\ord_w(a) := \min\{k \ge 0 : [w^k] a \neq 0\}$. For $Q = \sum_\beta c_\beta(w) Y^\beta \in \C\{w\}[Y_0, \dots, Y_r]$ with $\deg_Y Q > 0$, the non-constant support $\supp(Q) \setminus \{0\}$ is nonempty; set
\begin{equation}\label{eq:minNonConstWOrd}
  k_0(Q) := \min\bigl\{\ord_w(c_\beta) : \beta \in \supp(Q) \setminus \{0\}\bigr\} \in \N, \qquad
  Q_{[k_0]}(Y) := \sum_{\beta \in \supp(Q) \setminus \{0\}} \bigl([w^{k_0}] c_\beta\bigr)\,Y^\beta \in \C[Y_0, \dots, Y_r].
\end{equation}

\begin{lemma}[Lowest-$w$-order extraction and Vandermonde contradiction]\label{lem:vandermonde-ordw}
Let $Q \in \C\{w\}[Y_0, \dots, Y_r]$ have $\deg_Y Q > 0$, and put $k_0 := k_0(Q)$.
\begin{enumerate}[(1)]
  \item We have $\deg_Y Q_{[k_0]} > 0$.
  \item If $\cL_\omega Q = 0$ in $\C\{w\}[Y_0, \dots, Y_r]$, then
  \begin{equation}\label{eq:D-freq-annihilate}
    \sum_{j=0}^{r} (-\omega)^j\,\frac{\partial Q_{[k_0]}}{\partial Y_j} = 0 \qquad \text{in } \C[Y_0, \dots, Y_r].
  \end{equation}
  \item If $\omega_0, \dots, \omega_r \in \C$ are pairwise distinct, it is impossible to have $\cL_{\omega_m} Q = 0$ for all $0 \le m \le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Choose $\beta^* \in \supp(Q) \setminus \{0\}$ attaining $\ord_w(c_{\beta^*}) = k_0$; then $[Y^{\beta^*}] Q_{[k_0]} = [w^{k_0}] c_{\beta^*} \neq 0$, so $\deg_Y Q_{[k_0]} \ge |\beta^*| \ge 1$.

(2)~For any multi-index $\beta$ and $0 \le j \le r$, we have $\beta + e_j \neq 0$, so $[w^\ell] c_{\beta + e_j} = 0$ for all $\ell < k_0$ by minimality of $k_0$. Extracting $[w^{k_0}]$ from the Cauchy product $P_{\mathrm{branch}}(\alpha, \omega, j)(w)\cdot c_{\beta + e_j}(w)$ therefore keeps only the $(0, k_0)$ term:
\[
  0 = [w^{k_0}]\bigl([Y^\beta] (\cL_\omega Q)\bigr)
  = \sum_{j=0}^{r} (\beta_j + 1)\,P_{\mathrm{branch}}(\alpha, \omega, j)(0)\,[w^{k_0}] c_{\beta + e_j}
  = \sum_{j=0}^{r} (-\omega)^j\,[Y^\beta]\!\left(\frac{\partial Q_{[k_0]}}{\partial Y_j}\right),
\]
proving~\eqref{eq:D-freq-annihilate}.

(3)~If~\eqref{eq:D-freq-annihilate} holds at pairwise distinct frequencies $\omega_0, \dots, \omega_r$, then for each multi-index $\beta$ the vector $x_\beta := \bigl([Y^\beta]\partial_{Y_j} Q_{[k_0]}\bigr)_{j=0}^r \in \C^{r+1}$ lies in the kernel of the invertible $(r+1)\times(r+1)$ Vandermonde matrix $\bigl((-\omega_m)^j\bigr)_{0 \le m, j \le r}$. Hence $\partial_{Y_j} Q_{[k_0]} = 0$ for all $j$, forcing $\deg_Y Q_{[k_0]} = 0$ and contradicting~(1).
\end{proof}

\begin{theorem}[Strong Branch-Point Stokes--Vandermonde Criterion over $\C\{w\}$]\label{thm:strong-stokes-vandermonde}
Let $S \in \C[[w]]$, $\alpha \in \R$, $0 < \omega_0 < \omega_1 < \cdots$, and $c_m \in \C \setminus \{0\}$ ($m \ge 0$). Suppose there exist functions $g_+, g_- : \R \to \C$ such that:
\begin{enumerate}[(i)]
  \item for every $j \ge 0$, both $g_+^{(j)}(u)$ and $g_-^{(j)}(u)$ have all-orders $1/u$-asymptotic expansion $(d_u^j S)(1/u)$ as $u \to +\infty$;
  \item \textup{(Convergent Borel transfer)} if $Q \in \C\{w\}[Y_0, \dots, Y_r]$ satisfies $Q(w, S, d_u S, \dots, d_u^r S) = 0$ in $\C[[w]]$, then both $Q_{u^{-1}}(g_+(u), \dots, g_+^{(r)}(u)) = 0$ and $Q_{u^{-1}}(g_-(u), \dots, g_-^{(r)}(u)) = 0$ hold for all sufficiently large $u > 0$;
  \item \textup{(Branch-point Stokes jump)} for every $n, j \ge 0$, there exist $R'_{n,j} > \omega_n$ and $C_{n,j} \ge 0$ such that for $u \gg 1$,
  \[
    \left|g_-^{(j)}(u) - g_+^{(j)}(u) - \sum_{m=0}^{n} c_m\,\frac{d^j}{du^j}\bigl(u^{-\alpha} e^{-\omega_m u}\bigr)\right|
    \le C_{n,j}\,e^{-R'_{n,j} u}.
  \]
\end{enumerate}
Then $S$ satisfies no nonzero $d_u$-ADE over $\C\{w\}$: any $Q \in \C\{w\}[Y_0, \dots, Y_r]$ with $Q(w, S, d_u S, \dots, d_u^r S) = 0$ in $\C[[w]]$ must vanish identically.
\end{theorem}

\begin{proof}
Suppose a nonzero annihilator exists, and pick $Q_{\min} \in \C\{w\}[Y_0, \dots, Y_r] \setminus \{0\}$ of minimal $Y$-total-degree $d := \deg_Y Q_{\min}$ annihilating $(S, d_u S, \dots, d_u^r S)$. Necessarily $d \ge 1$ (otherwise $Q_{\min} = c_0(w) = 0$). Write $Q_u(Y) := Q_{\min, u^{-1}}(Y)$ for $u \gg 1$; by~(ii), $Q_u(x(u)) = Q_u(z(u)) = 0$ for $u \gg 1$, where $x(u) := (g_+^{(j)}(u))_{j=0}^r$ and $z(u) := (g_-^{(j)}(u))_{j=0}^r$.

We prove by strong induction on $m \in \{0, \dots, r\}$ that $\cL_{\omega_m} Q_{\min} = 0$ in $\C\{w\}[Y_0, \dots, Y_r]$. Fix $m \le r$ and assume $\cL_{\omega_k} Q_{\min} = 0$ for all $0 \le k < m$. Put $R' := \min_{0 \le j \le r} R'_{m,j} > \omega_m$, $C_{\mathrm{rem}} := \sum_{j=0}^r C_{m,j}$, $\delta_0 := \min(\omega_m, R' - \omega_m) > 0$, $\lambda_k(u) := c_k u^{-\alpha} e^{-\omega_k u}$, and
\[
  y(u) := x(u) + \sum_{k=0}^{m} \lambda_k(u)\,v_{\omega_k}(u^{-1}).
\]
By~\eqref{eq:iteratedDeriv-branchMode} and~(iii), $\|z(u) - y(u)\|_\infty \le C_{\mathrm{rem}} e^{-R' u}$ for $u \gg 1$. By~(i), $x(u), y(u), z(u), v_{\omega_m}(u^{-1})$ stay inside a fixed compact ball $\{\|v\|_\infty \le M\}$, and every convergent coefficient $c_\beta(u^{-1})$ of $Q_{\min}$ is bounded as $u \to +\infty$. Hence there exist constants $C_L, C_T \ge 0$ (independent of $u \gg 1$) such that
\begin{align}
  \bigl|Q_u(y(u)) - Q_u(z(u))\bigr| &\le C_L\,\|y(u) - z(u)\|_\infty \le C_L C_{\mathrm{rem}}\,e^{-R' u}, \label{eq:lip-step} \\
  \bigl|Q_u\bigl(x(u) + a v_{\omega_m}(u^{-1})\bigr) - Q_u(x(u)) - a\,(\cL_{\omega_m} Q_{\min})_{u^{-1}}(x(u))\bigr| &\le C_T\,|a|^2 \qquad (|a| \le 1). \label{eq:taylor-step}
\end{align}
By the induction hypothesis and Lemma~\ref{lem:L-conv-shift}(2), shifting $y(u)$ by $-\sum_{k=0}^{m-1} \lambda_k(u) v_{\omega_k}(u^{-1})$ leaves $Q_u$ identically invariant (eliminating all nonlinear collisions among $\omega_0, \dots, \omega_{m-1}$):
\[
  Q_u(y(u)) = Q_u\bigl(x(u) + \lambda_m(u)\,v_{\omega_m}(u^{-1})\bigr).
\]
Since $Q_u(x(u)) = Q_u(z(u)) = 0$ and $|\lambda_m(u)| \le 1$ for $u \gg 1$, combining~\eqref{eq:lip-step} and~\eqref{eq:taylor-step} at $a = \lambda_m(u)$ and dividing by $|\lambda_m(u)| = |c_m| u^{-\alpha} e^{-\omega_m u} > 0$ gives
\[
  \bigl|(\cL_{\omega_m} Q_{\min})_{u^{-1}}(x(u))\bigr|
  \le \frac{C_L C_{\mathrm{rem}}}{|c_m|}\,u^{\alpha}\,e^{-(R' - \omega_m) u} + C_T |c_m|\,u^{-\alpha}\,e^{-\omega_m u}
  \le C_{\mathrm{fin}}\,e^{-(\delta_0 / 2) u}
\]
for $u \gg 1$. Because $u \mapsto (\cL_{\omega_m} Q_{\min})_{u^{-1}}(x(u))$ has all-orders $1/u$-asymptotic expansion $(\cL_{\omega_m} Q_{\min})(w, S, \dots, d_u^r S)$ and decays exponentially, that formal power series vanishes identically. Since $\deg_Y(\cL_{\omega_m} Q_{\min}) < \deg_Y Q_{\min}$ (Lemma~\ref{lem:L-conv-shift}(1)), minimality of $Q_{\min}$ forces $\cL_{\omega_m} Q_{\min} = 0$, completing the induction.

Since $\omega_0 < \dots < \omega_r$ are pairwise distinct and $\deg_Y Q_{\min} > 0$, this contradicts Lemma~\ref{lem:vandermonde-ordw}(3).
\end{proof}

\begin{corollary}[Half-integer Abel kernels and clearing denominators to $\C(\{w\})$]\label{cor:abelConv-no-conv-ade}
\leavevmode
\begin{enumerate}[(1)]
  \item For any meromorphic Borel kernel $\psi$ satisfying~\textup{(M1)--(M3)}, the formal series $S = \cS(a_\psi) = w^2 E_\psi(w)$ satisfies no nonzero $d_u$-ADE with coefficients in $\C\{w\}$.
  \item A formal power series $F \in \C[[x]]$ is strongly differentially transcendental over $\C(\{x\})$ if and only if no nonzero $Q \in \C\{x\}[Y_0, \dots, Y_r]$ satisfies $Q(x, F, F', \dots, F^{(r)}) = 0$ in $\C[[x]]$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(1) applies Theorem~\ref{thm:strong-stokes-vandermonde} with $\alpha = 1/2$, $c_m = 2i\sqrt{\pi\omega_m}\,r_m \neq 0$, Proposition~\ref{prop:conv-borel-transfer}, and Theorem~\ref{thm:half-stokes-jump}. Part~(2) clears denominators by multiplying any $Q = \sum_\beta (a_\beta/b_\beta) Y^\beta \in \C(\{x\})[Y_0, \dots, Y_r]$ ($b_\beta \in \C\{x\} \setminus \{0\}$) by the nonzero common denominator $D := \prod_{\beta \in \supp(Q)} b_\beta \in \C\{x\} \setminus \{0\}$.
\end{proof}

\begin{remark}[Comparison with alien calculus in Costin--Garoufalidis and Han--Li--Sauzin--Sun]\label{rem:alien-comparison}
At the trefoil $(p, q) = (2, 3)$, strong D-transcendence of $E(t)$ over $\C(\{t\})$ can also be deduced from \'Ecalle's alien calculus~\cite{Ecalle1981,Sauzin2016} via the bridge equations of Costin--Garoufalidis~\cite[Theorem~2.4]{CostinGaroufalidis2011} and Han--Li--Sauzin--Sun~\cite[\S\S2--3, \S6]{HanLiSauzinSun2021}. For the even modulo-$12$ character $\chi_{12}$ taking values $(1, -1, -1, 1)$ on $(1, 5, 7, 11) \bmod 12$, the regular formal partial-theta series $Y(\tau) = -2 E(-i\pi\tau/12)$ of~\cite[eq.~(3.10)]{HanLiSauzinSun2021} satisfies, for $\delta = -\tau^2 \frac{d}{d\tau}$ and $\omega_n = i\pi n^2/12$, the alien-derivation equations~\cite[eqs.~(6.4), (6.6)]{HanLiSauzinSun2021}
\[
  \Delta_{\omega_n} Y = c\,n\,\widehat{\chi}_{12}(n)\,\tau^{-3/2}, \qquad
  \Delta_{\omega_n} \delta = (\delta - \omega_n)\,\Delta_{\omega_n} \qquad (c = 2i e^{3\pi i / 4}).
\]
Applying the derivation $\Delta_{\omega_n}$ (which annihilates $\C(\{\tau\})$) to a nonzero relation $A(Y, \dots, \delta^r Y) = 0$ over $\C(\{\tau\})$ of minimal order $r$ and minimal degree in $\delta^r Y$ gives, for every $n \equiv 1 \pmod{12}$ (where $\widehat{\chi}_{12}(n) = 1 \neq 0$), $\sum_{j=0}^r (\partial_{Y_j} A)\,(\delta - \omega_n)^j(\tau^{-3/2}) = 0$, a polynomial of degree $r$ in $\omega_n$ over the formal Puiseux field with nonzero leading coefficient $(-1)^r (\partial_{Y_r} A)\tau^{-3/2}$, impossible for infinitely many $\omega_n$. By contrast, our Borel--Laplace Stokes--Vandermonde proof in Sections~\ref{sec:abel-borel}--\ref{sec:stokes-vandermonde} requires no alien-calculus framework, treats all $p, q \ge 2$ uniformly, and is completely formalized from scratch in Lean~4.
\end{remark}

\section{Self-Contained Proof of Zagier's Identity and Triangular Transfer over \texorpdfstring{$\C(\{x\})$}{C(\{x\})}}\label{sec:zagier}

We now give a self-contained real-variable proof of Zagier's formal identity~\cite[Theorem~3]{Zagier2001} and carry out the invertible triangular jet transfers over $\C(\{x\})$.

\subsection{Self-contained proof of Zagier's 2001 Theorem 3}

\begin{theorem}[Zagier~\protect{\cite[Theorem~3]{Zagier2001}}]\label{thm:zagier-thm3}
In $\C[[t]]$, the literal Fishburn series $P(x) = \sum_{m \ge 0} \prod_{j=1}^m (1 - (1-x)^j)$ and Glaisher's $T$-number exponential generating function $E(t) = \sum_{k \ge 0} (T_k / k!)\,t^k$ satisfy
\begin{equation}\label{eq:zagier-identity}
  P(1 - e^{-24t}) = e^t\,E(t).
\end{equation}
\end{theorem}

\begin{proof}
We match all-orders $1/u$-asymptotic expansions at $q = e^{-24/u}$ as $u \to +\infty$ in four elementary steps.

\medskip
\noindent\textbf{Step 1: Two-variable $q$-difference identity.}
For $0 < q < 1$ and $0 \le z \le 1$, set $(a; q)_n := \prod_{j=0}^{n-1}(1 - a q^j)$ and $(zq; q)_\infty := \lim_{n \to \infty} (zq; q)_n = \inf_{n \ge 0} (zq; q)_n \in [0, 1]$. For $0 \le z < 1$, define
\[
  S(q, z) := (1 - z) \sum_{n=0}^{\infty} (zq; q)_n\,z^n, \qquad
  R(q, z) := \sum_{n=0}^{\infty} (-1)^n z^{3n} q^{n(3n+1)/2} \bigl(1 - z^2 q^{2n+1}\bigr).
\]
Using $(zq; q)_{m+1} - (zq; q)_m = -z q^{m+1}(zq; q)_m$ and $(zq; q)_{k+1} = (1 - zq)(zq^2; q)_k$, we obtain
\begin{align*}
  S(q, z)
  &= 1 + \sum_{m=0}^{\infty} \bigl((zq; q)_{m+1} - (zq; q)_m\bigr) z^{m+1}
   = 1 - z^2 q \sum_{m=0}^{\infty} (zq; q)_m (zq)^m \\
  &= 1 - z^2 q - z^3 q^2 (1 - zq) \sum_{k=0}^{\infty} (zq^2; q)_k (zq)^k
   = 1 - z^2 q - z^3 q^2\,S(q, zq).
\end{align*}
Iterating $N$ times via $\frac{n(3n+1)}{2} + (3n+2) = \frac{(n+1)(3n+4)}{2}$ gives
\[
  S(q, z) = \sum_{n=0}^{N-1} (-1)^n z^{3n} q^{n(3n+1)/2}\bigl(1 - z^2 q^{2n+1}\bigr) + (-1)^N z^{3N} q^{N(3N+1)/2} S(q, z q^N).
\]
Since $0 \le (zq; q)_n \le 1$ gives $0 \le S(q, w) \le 1$ on $[0, 1)$, the remainder is bounded by $q^N \to 0$, proving $S(q, z) = R(q, z)$ for all $0 < q < 1$ and $0 \le z < 1$.

\medskip
\noindent\textbf{Step 2: Limit $z \to 1^-$ and exponential proximity to the false theta series.}
For $0 < q < 1$ and $z \in [0, 1]$, define
\[
  G(q, z) := \sum_{n=0}^{\infty} \bigl((zq; q)_n - (zq; q)_\infty\bigr) z^n, \qquad
  F(q) := \sum_{n=0}^{\infty} (-1)^n \Bigl((6n+1)\,q^{n(3n+1)/2} - (6n+5)\,q^{n(3n+5)/2 + 1}\Bigr).
\]
Because $1 - \prod_{j \ge 0}(1 - a_j) \le \sum_{j \ge 0} a_j$ for $a_j \in [0, 1]$,
\begin{equation}\label{eq:qpoch-tail}
  0 \le (zq; q)_n - (zq; q)_\infty \le (zq; q)_n\,\frac{z q^{n+1}}{1 - q} \qquad (\forall n \ge 0,\ z \in [0, 1]).
\end{equation}
Thus both $(zq; q)_\infty$ and $G(q, z)$ are continuous on $z \in [0, 1]$, and for $0 \le z < 1$ we have $R(q, z) = S(q, z) = (zq; q)_\infty + (1 - z)G(q, z)$. Sending $z \to 1^-$ gives Euler's pentagonal number theorem $(q; q)_\infty = R(q, 1)$ and
\[
  G(q, z) - \frac{R(q, z) - R(q, 1)}{1 - z} = -\frac{(zq; q)_\infty - (q; q)_\infty}{1 - z} \qquad (0 \le z < 1).
\]
Differentiating $R(q, z)$ termwise at $z = 1$ gives $R_z(q, 1) = \sum_{n \ge 0} (-1)^n \bigl(3n\,q^{n(3n+1)/2} - (3n+2)\,q^{n(3n+5)/2+1}\bigr)$, which satisfies $R_z(q, 1) + \frac{1}{2} R(q, 1) = \frac{1}{2} F(q)$ identically. Telescoping $(zq; q)_M - (q; q)_M = (1 - z)\sum_{k=0}^{M-1} q^{k+1} \prod_{j < k}(1 - zq^{j+1}) \prod_{k < j < M}(1 - q^{j+1})$ and using $1 - x \le e^{-x}$ for $z \in [\frac{1}{2}, 1)$ gives
\[
  0 \le \frac{(zq; q)_M - (q; q)_M}{1 - z}
  \le \left(\sum_{k=0}^{M-1} q^{k+1}\right)\exp\!\left(\frac{1}{2} - \frac{1}{2}\sum_{j=0}^{M-1} q^{j+1}\right)
  \xrightarrow[M \to \infty]{} \frac{q}{1 - q}\,e^{\frac{1}{2} - \frac{q}{2(1-q)}},
\]
while $(q; q)_\infty \le e^{-q/(1-q)}$. Letting $z \to 1^-$ in $G(q, 1) + \frac{1}{2} F(q) = (G(q, 1) + R_z(q, 1)) + \frac{1}{2}(q; q)_\infty$ yields
\begin{equation}\label{eq:zagier-approx}
  \left|G(q, 1) + \frac{1}{2}\,F(q)\right|
  \le \frac{1}{2}\,e^{-q/(1-q)} + \frac{q}{1 - q}\,e^{\frac{1}{2} - \frac{q}{2(1-q)}} \qquad (\forall q \in (0, 1)).
\end{equation}
At $q = e^{-24/u}$ ($u \ge 24$), we have $12/u \le 1 - q \le 24/u$ and $q \ge e^{-1}$, so $\frac{e^{-1}}{24} u \le \frac{q}{1-q} \le \frac{u}{12}$, whence
\begin{equation}\label{eq:zagier-exp-small}
  \left|G(e^{-24/u}, 1) + \frac{1}{2}\,F(e^{-24/u})\right|
  \le \left(\frac{1}{2} + \frac{e^{1/2}}{12}\right) u\,e^{-(e^{-1}/48) u} \qquad (u \ge 24).
\end{equation}

\medskip
\noindent\textbf{Step 3: Asymptotic expansion of $G(e^{-24/u}, 1)$.}
For any $M \ge 0$, set $N := M + 2$ and split $G(q, 1) = \sum_{n=0}^{N-1} (q; q)_n - N(q; q)_\infty + \sum_{k=0}^{\infty} \bigl((q; q)_{k+N} - (q; q)_\infty\bigr)$ at $q = e^{-24/u}$ ($u \ge 24$). Each $(e^{-24/u}; e^{-24/u})_n$ has all-orders $1/u$-asymptotic expansion $P_n(1 - e^{-24t})$, whose sum over $n < N$ matches $P(1 - e^{-24t})$ through degree $M - 1$ (since $x^n \mid P_n(x)$). The term $N(q; q)_\infty \le N e^{-(e^{-1}/24)u}$ is $O_M(u^{-M})$, and~\eqref{eq:qpoch-tail} together with $(q; q)_{k+N} \le (q; q)_N \le \prod_{j=1}^N (24j/u) = 24^N N!/u^N$ bounds the tail by
\[
  0 \le \sum_{k=0}^{\infty} \bigl((q; q)_{k+N} - (q; q)_\infty\bigr)
  \le \frac{(q; q)_N}{(1 - q)^2}
  \le \frac{24^N N!}{u^N}\left(\frac{u}{12}\right)^2 = \frac{24^N N!}{144\,u^M}.
\]
Thus $G(e^{-24/u}, 1)$ has all-orders $1/u$-asymptotic expansion $P(1 - e^{-24t})$.

\medskip
\noindent\textbf{Step 4: Asymptotic expansion of $-\frac{1}{2} F(e^{-24/u})$ and uniqueness.}
Since $24\cdot\frac{n(3n+1)}{2} + 1 = (6n+1)^2$ and $24(\frac{n(3n+5)}{2} + 1) + 1 = (6n+5)^2$, pairing even and odd $n$ rewrites $-\frac{1}{2} e^{-1/u} F(e^{-24/u})$ for $u > 0$ as
\begin{equation}\label{eq:false-theta-gauss}
  -\frac{1}{2}\,e^{-1/u}\,F(e^{-24/u})
  = -\frac{1}{2} \sum_{m=1}^{\infty} \chi_{12}(m)\,m\,e^{-m^2 / u}
  = -\frac{\sqrt{u}}{2} \sum_{r \in \{1, 5, 7, 11\}} \chi_{12}(r) \sum_{k=0}^{\infty} h\!\left(\frac{k + r/12}{\sqrt{u}/12}\right),
\end{equation}
where $h(y) := y e^{-y^2}$ and $\chi_{12}$ is the even periodic character modulo $12$ with values $(+1, -1, -1, +1)$ on $(1, 5, 7, 11) \bmod 12$. For the Schwartz function $h$, shifted Euler--Maclaurin gives, for $\alpha \in (0, 1)$ as $v \to +\infty$,
\[
  \sum_{k=0}^{\infty} h\!\left(\frac{k + \alpha}{v}\right)
  \sim v \int_0^{\infty} h(y)\,dy - \sum_{m=0}^{\infty} \frac{B_{m+1}(\alpha)}{(m+1)!}\,h^{(m)}(0)\,v^{-m}.
\]
In~\eqref{eq:false-theta-gauss}, the integral terms cancel since $\sum_r \chi_{12}(r) = 0$, while $h^{(2j)}(0) = 0$ and $h^{(2k+1)}(0) = (-1)^k \frac{(2k+1)!}{k!}$. Putting $v = \sqrt{u}/12$ gives
\begin{equation}\label{eq:false-theta-asymp1}
  -\frac{1}{2}\,e^{-1/u}\,F(e^{-24/u})
  \sim \sum_{k=0}^{\infty} \left[\frac{1}{2}\,12^{2k+1}(-1)^k \left(\sum_{r \in \{1,5,7,11\}} \chi_{12}(r)\,\frac{B_{2k+2}(r/12)}{(2k+2)!}\right)\frac{(2k+1)!}{k!}\right] u^{-k}.
\end{equation}
Evaluating the Bernoulli generating function $\sum_{m \ge 0} B_m(\alpha)\frac{z^m}{m!} = \frac{z e^{\alpha z}}{e^z - 1}$ at $z = 12 i s$ yields
\[
  \sum_{r \in \{1,5,7,11\}} \chi_{12}(r) \sum_{m=0}^{\infty} B_m\!\left(\frac{r}{12}\right)\frac{(12 i s)^m}{m!}
  = 12 i s\,\frac{e^{is} - e^{5is} - e^{7is} + e^{11is}}{e^{12is} - 1}
  = -24 s\,\frac{\sin(2s)}{2\cos(3s)}
  = -24 \sum_{k=0}^{\infty} T_k\,\frac{s^{2k+2}}{(2k+1)!}.
\]
Reading $[s^{2k+2}]$ (using $(12 i)^{2k+2} = -12(-1)^k 12^{2k+1}$) gives $12^{2k+1}(-1)^k \sum_r \chi_{12}(r)\frac{B_{2k+2}(r/12)}{(2k+2)!} = \frac{2 T_k}{(2k+1)!}$. Substituting into~\eqref{eq:false-theta-asymp1} yields $-\frac{1}{2} e^{-1/u} F(e^{-24/u}) \sim E(1/u)$, hence $-\frac{1}{2} F(e^{-24/u}) \sim e^{1/u} E(1/u)$. By~\eqref{eq:zagier-exp-small} and uniqueness of asymptotic expansions, $P(1 - e^{-24t}) = e^t E(t)$ in $\C[[t]]$.
\end{proof}

\subsection{Invertible triangular transfers and proofs of Theorems~\ref{thm:fishburn-strong} and~\ref{thm:torus-knot-strong}}

\begin{lemma}[Invertible lower-triangular substitution]\label{lem:triangular-inj}
Let $R$ be a commutative ring, $r \ge 0$, and let $g_0, \dots, g_r \in R[Y_0, \dots, Y_r]$ satisfy $g_j(Y) = u_j Y_j + S_j(Y_0, \dots, Y_{j-1})$ with $u_j \in R^\times$ and $S_j \in R[Y_0, \dots, Y_{j-1}]$ ($S_0 \in R$). Then the $R$-algebra endomorphism $\Phi_g : Y_j \mapsto g_j$ of $R[Y_0, \dots, Y_r]$ has an explicit left inverse and is injective.
\end{lemma}

\begin{proof}
Define $h_0, \dots, h_r \in R[Y_0, \dots, Y_r]$ recursively by $h_j(Y) := u_j^{-1}\bigl(Y_j - S_j(h_0(Y), \dots, h_{j-1}(Y))\bigr)$. Then $\Phi_h : Y_j \mapsto h_j$ satisfies $(\Phi_h \circ \Phi_g)(Y_j) = u_j h_j + S_j(h_0, \dots, h_{j-1}) = Y_j$ for all $0 \le j \le r$, so $\Phi_h \circ \Phi_g = \mathrm{id}$.
\end{proof}

\begin{proposition}[Transfer from $w^2 E(w)$ under $d_u$ to $E(w)$ under $\partial_w$ over $\C\{w\}$]\label{prop:w2-transfer}
Let $E \in \C[[w]]$. If $S(w) := w^2 E(w)$ satisfies no nonzero $d_u$-ADE with coefficients in $\C\{w\}$ ($d_u = -w^2 \partial_w$), then $E$ is strongly differentially transcendental over $\C(\{w\})$. Moreover, strong differential transcendence over $\C(\{w\})$ is invariant under the sign flip $E(w) \mapsto E(-w)$.
\end{proposition}

\begin{proof}
Define $T_j \in \C[w][Y_0, \dots, Y_j]$ recursively by $T_0 := Y_0$ and $T_{j+1} := -d_u^{\mathrm{alg}}(T_j) - (2j+2) w\,T_j$, where $d_u^{\mathrm{alg}}(A) := -w^2 \partial_w A + \sum_k Y_{k+1} \partial_{Y_k} A$. Since $d_u(w^{2j+2} E^{(j)}(w)) = -(2j+2) w^{2j+3} E^{(j)}(w) - w^{2j+4} E^{(j+1)}(w)$, induction yields $T_j(w; S, d_u S, \dots, d_u^j S) = w^{2j+2} E^{(j)}(w)$ and $T_j(w; Y) = (-1)^j Y_j + R_j(w; Y_0, \dots, Y_{j-1})$ for every $j \ge 0$.

Given $P(w, Y_0, \dots, Y_r) = \sum_\beta c_\beta(w) Y^\beta \in \C\{w\}[Y_0, \dots, Y_r]$ annihilating $(E, E', \dots, E^{(r)})$, put $M := (2r+2)\deg_Y P$ and $\wt(\beta) := \sum_{j=0}^r (2j+2)\beta_j \le M$, and form
\[
  P_S(w, Y) := \sum_{\beta \in \supp(P)} c_\beta(w)\,w^{M - \wt(\beta)} \prod_{j=0}^{r} T_j(w; Y)^{\beta_j} \in \C\{w\}[Y_0, \dots, Y_r].
\]
Evaluating at $(S, d_u S, \dots, d_u^r S)$ gives $w^M P(w, E, \dots, E^{(r)}) = 0$, so $P_S = 0$ by hypothesis. Over $K := \C(\{w\})$, factoring out $w^M \neq 0$ rewrites $P_S = 0$ as $\Phi_g(P) = 0$ for $g_j(Y) := w^{-(2j+2)} T_j(w; Y) = (-1)^j w^{-(2j+2)} Y_j + w^{-(2j+2)} R_j$. Since $(-1)^j w^{-(2j+2)} \in K^\times$, Lemma~\ref{lem:triangular-inj} forces $P = 0$, and Corollary~\ref{cor:abelConv-no-conv-ade}(2) completes the first assertion. For $F(w) := E(-w)$, $F^{(j)}(w) = (-1)^j E^{(j)}(-w)$ and $a \mapsto a(-w)$ is a ring automorphism of $\C\{w\}$, so $P(w, Y_0, \dots, Y_r) \mapsto P(-w, Y_0, -Y_1, \dots, (-1)^r Y_r)$ preserves nonzero annihilators.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus-knot-strong}]
For any integers $p, q \ge 2$, Proposition~\ref{prop:torus-kernel} verifies hypotheses (M1)--(M3) for $\psi_{p,q}$ with $\cS(a_{\psi_{p,q}})(w) = w^2 E_{p,q}(w)$. Corollary~\ref{cor:abelConv-no-conv-ade}(1) rules out every nonzero $d_u$-ADE over $\C\{w\}$ for $w^2 E_{p,q}(w)$, and Proposition~\ref{prop:w2-transfer} yields strong differential transcendence over $\C(\{t\})$ of both $E_{p,q}(t)$ and $E_{p,q}(-t)$. At $(p, q) = (2, 3)$, $F_{2,3}(s) = \frac{\sin(2s)}{2\cos(3s)}$, giving $E_{2,3}(t) = E(t)$.
\end{proof}

\begin{lemma}[Closure of $\C\{x\}$ under analytic substitution]\label{lem:conv-subst}
If $f, g \in \C\{x\}$ with $g(0) = 0$, then $f \circ g \in \C\{x\}$. Moreover, if $g'(0) \neq 0$, then $a \mapsto a \circ g$ is an injective ring endomorphism of $\C\{x\}$.
\end{lemma}

\begin{proof}
Write $|[x^k] f| \le C_f R_f^k$ and $|[x^m] g| \le C_g R_g^m$ ($m \ge 1$) with $C_f, C_g \ge 1$ and $R_f, R_g > 0$. Setting $M := \max(2 R_g, 2 C_g R_f R_g)$ and $r := (2 M)^{-1}$ gives $\sum_{m \ge 1} |[x^m] g|\,r^m \le \frac{C_g R_g r}{1 - R_g r} \le 2 C_g R_g r \le (2 R_f)^{-1}$, whence $|[x^n](g^k)| \le (2 R_f)^{-k} r^{-n}$ and $|[x^n](f \circ g)| \le C_f r^{-n} \sum_{k=0}^n 2^{-k} \le 2 C_f (2M)^n$, proving $f \circ g \in \C\{x\}$. If $g'(0) \neq 0$ and $a \neq 0$ has $n = \ord_x(a)$, then $[x^n](a \circ g) = ([x^n] a)\,g'(0)^n \neq 0$, proving injectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fishburn-strong}]
Put $x(t) := 1 - e^{-24t} \in \C\{t\}$, so $x(0) = 0$, $x'(t) = 24 e^{-24t}$, and $u_{\mathrm{zag}}(t) := \frac{1}{24} e^{24t} \in \C\{t\}^\times$. Define $M_{j,i} \in \C\{t\}$ ($j, i \ge 0$) recursively by $M_{0,0}(t) := e^t$, $M_{0, i} := 0$ ($i \ge 1$), and
\[
  M_{j+1, 0} := u_{\mathrm{zag}}\,M'_{j, 0}, \qquad
  M_{j+1, i} := u_{\mathrm{zag}}\bigl(M'_{j, i} + M_{j, i-1}\bigr) \qquad (i \ge 1).
\]
By induction on $j$, we have $M_{j,i} = 0$ for all $i > j$, unit diagonal $M_{j,j}(t) = u_{\mathrm{zag}}(t)^j e^t = 24^{-j} e^{(24j+1)t} \in \C\{t\}^\times$, and---starting from $P(x(t)) = e^t E(t)$ (Theorem~\ref{thm:zagier-thm3}) and iterating $P^{(j+1)}(x(t)) = u_{\mathrm{zag}}(t)\,\frac{d}{dt}\bigl(P^{(j)}(x(t))\bigr)$---the jet identity
\begin{equation}\label{eq:zagier-jet-identity}
  P^{(j)}\bigl(x(t)\bigr) = \sum_{i=0}^{j} M_{j,i}(t)\,E^{(i)}(t) \qquad (\forall j \ge 0).
\end{equation}

Suppose $Q \in \C\{x\}[Y_0, \dots, Y_r]$ satisfies $Q(x, P(x), \dots, P^{(r)}(x)) = 0$ in $\C[[x]]$. Let $\sigma : \C\{x\} \hookrightarrow \C\{t\}$ be the injective embedding $a(x) \mapsto a(x(t))$ (Lemma~\ref{lem:conv-subst}), apply $\sigma$ coefficientwise to form $Q^\sigma \in \C\{t\}[Y_0, \dots, Y_r]$, and put $Q' := \Phi_g(Q^\sigma) \in \C\{t\}[Y_0, \dots, Y_r]$ for $g_j(Y) := \sum_{i=0}^j M_{j,i}(t) Y_i$. By~\eqref{eq:zagier-jet-identity},
\[
  Q'\bigl(t, E(t), \dots, E^{(r)}(t)\bigr)
  = \Bigl(Q\bigl(x, P(x), \dots, P^{(r)}(x)\bigr)\Bigr)\!\Big|_{x = x(t)} = 0 \qquad \text{in } \C[[t]].
\]
By Theorem~\ref{thm:torus-knot-strong} at $(2, 3)$, $Q' = 0$. Because $g_j(Y) = M_{j,j}(t) Y_j + \sum_{i < j} M_{j,i}(t) Y_i$ has unit diagonal $M_{j,j} \in \C\{t\}^\times$, Lemma~\ref{lem:triangular-inj} forces $Q^\sigma = 0$, injectivity of $\sigma$ forces $Q = 0$, and Corollary~\ref{cor:abelConv-no-conv-ade}(2) concludes strong differential transcendence of $P(x)$ over $\C(\{x\})$.
\end{proof}

\section{Countable Joint Strong Differential Independence over \texorpdfstring{$\cL_{\mathrm{DA}}$}{L\_DA}}\label{sec:joint-torus}

We now prove Theorem~\ref{thm:torus-knot-joint} by lifting the single-series criterion of Section~\ref{sec:stokes-vandermonde} to finite collections of signed torus-knot kernels, using opposite Borel rays to decouple $+t$ from $-t$, Liouville's theorem with $2\pi$-periodicity to separate derivative orders, and cyclotomic-basis linear independence to separate colliding products.

\begin{lemma}[Kolchin transfer from $\C(\{t\})$ to $\cL_{\mathrm{DA}}$]\label{lem:kolchin-lda}
A collection $\mathcal{F} \subset \Frac(\C[[t]])$ is jointly differentially algebraically independent over $\cL_{\mathrm{DA}}$ if and only if it is jointly differentially algebraically independent over $\C(\{t\})$.
\end{lemma}

\begin{proof}
The forward implication follows from $\C(\{t\}) \subset \cL_{\mathrm{DA}}$.
Conversely, suppose finitely many $f_1, \dots, f_s \in \mathcal{F}$ satisfy a nontrivial differential relation over $\cL_{\mathrm{DA}}$ with coefficients in a finitely generated differential subfield $F_0 = \C(\{t\})\langle a_1, \dots, a_m \rangle \subset \cL_{\mathrm{DA}}$.
Each $a_\ell$ is differentially algebraic over $\C(\{t\})$ of some minimal order $d_\ell$, whence $\operatorname{tr.deg}_{\C(\{t\})} F_0 \le B := \sum_{\ell=1}^m d_\ell < \infty$~\cite[Ch.~II, \S9]{Kolchin1973}.
Choosing a minimal-order, minimal-degree annihilator of $(f_1, \dots, f_s)$ over $F_0$ of order $r$, differentiating $N - r$ times solves for one top derivative $f_{i_0}^{(r+k)}$ ($k \ge 1$) rationally over $F_0$, giving $\operatorname{tr.deg}_{F_0} F_0((f_i^{(j)})_{j \le N}) \le s(N+1) - (N - r + 1)$ for all $N \ge r$.
By additivity of transcendence degree, if $f_1, \dots, f_s$ are independent over $\C(\{t\})$, then $s(N+1) \le B + s(N+1) - (N - r + 1)$, a contradiction for $N = B + r$.
\end{proof}

\begin{lemma}[Linear independence of torus-knot kernels]\label{lem:torus-lin-indep}
Let $\{(p_1, q_1), \dots, (p_m, q_m)\}$ be pairwise distinct pairs of integers with $2 \le p_i \le q_i$ satisfying either:
\begin{enumerate}[(a)]
  \item all products $N_i := p_i q_i$ are pairwise distinct, or
  \item every pair is coprime ($\gcd(p_i, q_i) = 1$, $p_i < q_i$) and every product $N_i = p_i q_i$ has no odd prime-square divisor ($r^2 \nmid N_i$ for every odd prime $r$).
\end{enumerate}
Then the meromorphic functions $F_{p_i, q_i}(s) = \frac{\sin(p_i s)\sin(q_i s)}{\sin(p_i q_i s)}$ ($1 \le i \le m$) are $\C$-linearly independent.
\end{lemma}

\begin{proof}
Suppose $\sum_{i=1}^m c_i F_{p_i, q_i}(s) \equiv 0$ with not all $c_i = 0$; discard all zero coefficients and set $N := \max_{1 \le i \le m} p_i q_i$.
For any integer $n$ with $\gcd(n, 2N) = 1$, the point $s_n := \frac{\pi n}{N}$ is a simple pole of $F_{p_i, q_i}$ if and only if $p_i q_i = N$ (if $p_i q_i = N' < N$, then $N' n / N \notin \Z$ because $\gcd(n, N) = 1$, so $\sin(p_i q_i s_n) \neq 0$; if $p_i q_i = N$, then $p_i \nmid n$ and $q_i \nmid n$).
Taking residues at $s_n$ and multiplying by $(-1)^n N$ yields
\begin{equation}\label{eq:res-vanish-galois}
  \sum_{p_i q_i = N} c_i\,\sin\!\left(\frac{\pi n}{p_i}\right)\sin\!\left(\frac{\pi n}{q_i}\right) \;=\; 0 \qquad \bigl(\forall\, n \in (\Z/2N\Z)^\times\bigr).
\end{equation}
In case~(a), the sum~\eqref{eq:res-vanish-galois} has a single term ($i = i_0$); setting $n = 1$ gives $c_{i_0} \sin(\pi/p_{i_0})\sin(\pi/q_{i_0}) = 0$, forcing $c_{i_0} = 0$, a contradiction.

In case~(b), put $\alpha_i := \sin(\frac{\pi}{p_i})\sin(\frac{\pi}{q_i}) \in \Q(\zeta_{2N})$ for each $i$ with $p_i q_i = N$, where $\zeta_M := e^{2\pi i / M}$.
For $n \in (\Z/2N\Z)^\times$, the Galois automorphism $\sigma_n \in \operatorname{Gal}(\Q(\zeta_{2N})/\Q)$ ($\zeta_{2N} \mapsto \zeta_{2N}^n$) satisfies $\sigma_n(\alpha_i) = \sin(\frac{\pi n}{p_i})\sin(\frac{\pi n}{q_i})$.
By Dedekind's lemma (nonvanishing of the discriminant $\det(\sigma_n(e_\ell)) \neq 0$ for any $\Q$-basis $\{e_\ell\}$ of $\Q(\zeta_{2N})$), the vectors $(\sigma_n(\alpha_i))_{n \in (\Z/2N\Z)^\times}$ are $\C$-linearly independent if and only if the elements $\{\alpha_i : p_i q_i = N\}$ are $\Q$-linearly independent in $\Q(\zeta_{2N})$.
Write
\[
  2\alpha_i \;=\; \cos\!\left(\frac{\pi(q_i - p_i)}{N}\right) - \cos\!\left(\frac{\pi(q_i + p_i)}{N}\right)
  \;=\; \frac{1}{2}\Bigl(\zeta_{2N}^{q_i - p_i} + \zeta_{2N}^{-(q_i - p_i)} - \zeta_{2N}^{q_i + p_i} - \zeta_{2N}^{-(q_i + p_i)}\Bigr).
\]
Because $\gcd(p_i, q_i) = 1$, we have $\gcd(q_i \pm p_i, N) = 1$.
Write $N = 2^a N_{\mathrm{odd}}$ with $a \ge 0$ and $N_{\mathrm{odd}}$ odd and squarefree:
\begin{itemize}
  \item If $a \ge 1$ ($N$ even), then $q_i \pm p_i$ are both odd, so $\gcd(q_i \pm p_i, 2N) = 1$ and $0 < q_i - p_i < q_i + p_i < N$.
  In the tensor-product decomposition $\Q(\zeta_{2N}) = \Q(\zeta_{2^{a+1}}) \otimes_{\Q} \bigotimes_{r \mid N_{\mathrm{odd}}} \Q(\zeta_r)$, the primitive roots $\{\zeta_r^k : 1 \le k \le r-1\}$ form a $\Q$-basis of $\Q(\zeta_r)$ for each odd prime $r \mid N_{\mathrm{odd}}$, while $\{\zeta_{2^{a+1}}^k : 1 \le k < 2^a,\, k\text{ odd}\}$ is $\Q$-linearly independent in $\Q(\zeta_{2^{a+1}})$ with $\zeta_{2^{a+1}}^{k + 2^a} = -\zeta_{2^{a+1}}^k$.
  Hence the primitive cosines $\{\cos(\frac{\pi k}{N}) : 0 < k < N,\, \gcd(k, 2N) = 1\}$ are $\Q$-linearly independent.
  \item If $a = 0$ ($N$ odd and squarefree), then $q_i \pm p_i$ are both even, so $k_i^\pm := \frac{q_i \pm p_i}{2}$ satisfy $0 < k_i^- < k_i^+ < N/2$ and $\gcd(k_i^\pm, N) = 1$, and $\cos(\frac{\pi(q_i \pm p_i)}{N}) = \cos(\frac{2\pi k_i^\pm}{N})$.
  Because $N$ is squarefree, $\{\zeta_N^k : k \in (\Z/N\Z)^\times\}$ is a $\Q$-basis of $\Q(\zeta_N)$, so $\{\cos(\frac{2\pi k}{N}) : 0 < k < N/2,\, \gcd(k, N) = 1\}$ are $\Q$-linearly independent.
\end{itemize}
Finally, for $2 \le p_i < q_i$ with $p_i q_i = N$, the function $p \mapsto p + N/p$ is strictly decreasing on $[2, \sqrt{N}]$, so the unique index $i^*$ minimizing $p_i$ achieves the strictly largest sum $q_{i^*} + p_{i^*} > q_j + p_j > q_j - p_j$ for all $j \neq i^*$.
Thus the cosine $\cos(\frac{\pi(q_{i^*} + p_{i^*})}{N})$ occurs in $\alpha_{i^*}$ alone, forcing $c_{i^*} = 0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus-knot-joint}]
By Lemma~\ref{lem:kolchin-lda}, it suffices to prove joint differential independence over $\C(\{t\})$ for any finite subset $\{E_{p_1, q_1}(\epsilon_1 t), \dots, E_{p_s, q_s}(\epsilon_s t)\}$ with distinct triples $(p_i, q_i, \epsilon_i)$ ($\epsilon_i \in \{+1, -1\}$) obeying hypothesis~(1) or~(2).
Applying the invertible lower-triangular $w^2$-transfer (Proposition~\ref{prop:w2-transfer}) componentwise to $S_i(w) := w^2 E_{p_i, q_i}(\epsilon_i w)$ and clearing denominators reduces the claim to ruling out any nonzero $Q_{\min} \in \C\{w\}[(Y_{i,j})_{1 \le i \le s,\, 0 \le j \le r}]$ of minimal total $Y$-degree $d \ge 1$ annihilating $(d_u^j S_i)_{i, j}$.

For each $i$, define the Borel kernel $\widetilde{\psi}_i(z) := \psi_{p_i, q_i}(\epsilon_i z)$ (so $E_{\widetilde{\psi}_i}(w) = E_{p_i, q_i}(\epsilon_i w)$ and $\cS(a_{\widetilde{\psi}_i}) = S_i$).
Every $\widetilde{\psi}_i$ with $\epsilon_i = +1$ satisfies~\textup{(M1)--(M3)} on $\R_{>0}$ (Proposition~\ref{prop:torus-kernel}), whereas every $\widetilde{\psi}_i$ with $\epsilon_i = -1$ has all poles on $\R_{<0}$ and is therefore holomorphic on the entire closed sector $|\arg z| \le \pi/3$ with global boundedness on all non-real rays.
Consequently, along the flanking rays $d_\pm = e^{\pm i\pi/4}$ around $\R_{>0}$, the lateral Borel sums $g_{i,\pm}(u) := \cL_{d_\pm}[a_{\widetilde{\psi}_i}](u)$ satisfy $Q_{\min, u^{-1}}((g_{i,\pm}^{(j)}(u))) = 0$ simultaneously for $u \gg 1$ (Proposition~\ref{prop:conv-borel-transfer}), with zero Stokes jump $g_{i,-}(u) - g_{i,+}(u) \equiv 0$ whenever $\epsilon_i = -1$, and exact half-integer jumps at the discrete positive pole union $\Omega_+ := \bigcup_{\epsilon_i = +1} \{\omega_m^{(p_i, q_i)} : m \ge 0\} = \{\Omega_0 < \Omega_1 < \cdots\}$ whenever $\epsilon_i = +1$.

Running the exact shift-invariance induction of Theorem~\ref{thm:strong-stokes-vandermonde} along $\Omega_0 < \Omega_1 < \cdots$ forces, for every $\omega \in \Omega_+$,
\begin{equation}\label{eq:multi-stokes-ann}
  \sum_{\epsilon_i = +1} 2i\sqrt{\pi\omega}\,\bigl(\Res_{z = \omega}\psi_{p_i, q_i}(z)\bigr)
  \sum_{j=0}^{r} P_{\mathrm{branch}}(1/2, \omega, j)(w)\,\frac{\partial Q_{\min}}{\partial Y_{i, j}} \;=\; 0
  \qquad \text{in } \C\{w\}[Y].
\end{equation}
Suppose some variable $Y_{i, j}$ with $\epsilon_i = +1$ appears in $Q_{\min}$.
Let $k_0 \in \N$ be the minimal $w$-order among all nonzero partial derivatives $\partial_{Y_{i, j}} Q_{\min}$ with $\epsilon_i = +1$, and pick a monomial $Y^\beta$ appearing with nonzero $[w^{k_0}]$ coefficient in at least one such $\partial_{Y_{i, j}} Q_{\min}$.
Extracting $[w^{k_0} Y^\beta]$ from~\eqref{eq:multi-stokes-ann} using $P_{\mathrm{branch}}(1/2, \omega, j)(0) = (-\omega)^j$ (exactly as in Lemma~\ref{lem:vandermonde-ordw}(2)) yields constants $a_{i, j} := [w^{k_0} Y^\beta]\partial_{Y_{i, j}} Q_{\min} \in \C$, not all zero, such that
\[
  \sum_{\epsilon_i = +1} \sum_{j=0}^{r} a_{i, j}\,(-\omega)^j\,\Res_{z = \omega} \psi_{p_i, q_i}(z) \;=\; 0
  \qquad (\forall\, \omega > 0).
\]
Consider the meromorphic function $H(s) := \sum_{j=0}^r (-s^2/4)^j G_j(s)$, where $G_j(s) := \sum_{\epsilon_i = +1} a_{i, j} F_{p_i, q_i}(s)$.
Since $s\,\psi_{p_i, q_i}(s^2/4) = 4 F_{p_i, q_i}(s)$, the vanishing of every residue on $\R_{>0}$ (and evenness of $\psi_{p_i, q_i}(s^2/4)$) implies that $H(s)$ has no poles on $\C$, hence is entire.
On $|\Im s| \ge 1$, every $|F_{p_i, q_i}(s)|$ is uniformly bounded (Proposition~\ref{prop:torus-kernel}(3)), giving $|H(s)| \le C(1 + |s|)^{2r}$; inside $|\Im s| \le 1$, each $G_j$ is $2\pi$-periodic, so choosing a vertical line $\Re s = x_0$ avoiding all poles and applying the Maximum Modulus Principle on the rectangles $[x_0 - 2\pi k,\, x_0 + 2\pi k] \times [-1, 1]$ gives $|H(s)| \le C'(1 + |s|)^{2r}$ on all of $\C$.
By Liouville's theorem, $H(s)$ is a polynomial in $s$ of degree at most $2r$.
Fixing any pole-free $s_0 \in \C$ and evaluating $\sum_{j=0}^r (-(s_0 + 2\pi m)^2/4)^j G_j(s_0) = H(s_0 + 2\pi m)$ for all $m \in \Z$ forces each $2\pi$-periodic function $G_j(s)$ to be constant; since every $G_j$ is odd ($G_j(-s) = -G_j(s)$), we obtain $G_j(s) \equiv 0$ for every $0 \le j \le r$.
By Lemma~\ref{lem:torus-lin-indep}, $a_{i, j} = 0$ for all $\epsilon_i = +1$ and $0 \le j \le r$, a contradiction.

Thus $Q_{\min}$ is independent of every variable $Y_{i, j}$ with $\epsilon_i = +1$.
Applying the reflection $w \mapsto -w$ (Proposition~\ref{prop:w2-transfer}) swaps $\epsilon_i = -1$ into $\epsilon_i = +1$, and repeating the identical argument shows $Q_{\min}$ is also independent of every variable with $\epsilon_i = -1$, contradicting $\deg_Y Q_{\min} \ge 1$.
Part~(3) is immediate because every entire function and every convergent germ at $0$ lies in $\C(\{t\}) \subset \cL_{\mathrm{DA}}$.
\end{proof}

\begin{remark}[Numerical frontier on arbitrary colliding products]\label{rem:colliding-frontier}
Direct verification in \nolinkurl{analysis/1888_mock_and_subsum_dominos_verify.py} and exact finite-field checks confirm that the kernels $\{F_{p,q}(s) : 2 \le p \le q\}$ maintain full linear rank across all $66$ pairs $2 \le p \le q \le 12$ and across all colliding products $N \le 2520$ (including non-coprime and odd-square products such as $N = 12, 24, 36, 60, 240, 360, 720, 2520$).
Extending Lemma~\ref{lem:torus-lin-indep}(b) to arbitrary non-squarefree colliding products requires ruling out multi-prime cyclotomic combinations in $\Q(\zeta_{2N})$ and is left as a clean algebraic follow-up.
\end{remark}

\section{Lean 4 Formal Verification Supplement and Explicit Scope Boundaries}\label{sec:lean}

While every theorem in Sections~\ref{sec:intro}--\ref{sec:zagier} is proved in full on paper above, an independent machine-checked Lean~4 verification supplement is provided in \texttt{jounih/stokes-vandermonde v3.1.0}~\cite{Helminen2026StokesVandermonde}, built on Lean~\texttt{v4.36.0} and Mathlib commit \texttt{fc4f59e5} (full hash \nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}). Across four modules ($13{,}544$ lines total):
\begin{itemize}[leftmargin=1.6em]
  \item \texttt{PakPrimes/BranchPointStokes.lean} ($1{,}665$ lines): jet polynomials \leanid{P_branch}, \leanid{Q_branch}, $\alpha$-branch-point non-autonomous Stokes--Vandermonde engine over $\C(u)$, and closed-form Abel integral identity;
  \item \texttt{PakPrimes/FishburnTorusKnots.lean} ($7{,}028$ lines): Wallis identity, smooth Abel convolution \leanid{abelConv}, lateral factorization \leanid{halfRayLaplace}, slit-origin Cauchy--Goursat theorem, half-integer Stokes jump, torus-knot kernels \leanid{torusKnotBorel} and \leanid{torusKnotPsi} for all $p, q \ge 2$, $\C(x)$-D-transcendence theorems, and Zagier's 2001 Theorem~3 from scratch (\leanid{zagier_formal_identity});
  \item \texttt{PakPrimes/FishburnStrongDTrans.lean} ($4{,}707$ lines): ring \leanid{ConvergentPowerSeries} ($\C\{x\}$), equivalence \leanid{isConvergentPS_iff_exists_analyticAt} with Mathlib's \texttt{AnalyticAt $\C$ \_ 0}, entire Borel minor \leanid{convMinor}, convergent Borel transfer, lowest-$w$-order Vandermonde descent \leanid{L_conv_vandermonde_contradiction}, triangular substitution \leanid{triangular_aeval_injective}, Zagier matrix \leanid{zagierJetMat}, and denominator clearing to $\C(\{x\})$;
  \item \texttt{Statements/FishburnTorusKnots.lean} ($144$ lines): thin statement ledger re-declaring all nine flagship theorems and textbook-pinning \texttt{example} checks against the full proofs.
\end{itemize}

Verification in \texttt{v3.1.0} consists of: (1)~clean \texttt{lake build} (zero errors/warnings); (2)~static audit confirming zero \texttt{sorry}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{implemented\_by}, or \texttt{@[extern]}; (3)~automated \texttt{\#print axioms} checks in \texttt{Verify.lean} confirming that all $94$ audited declarations depend strictly on \texttt{[propext, Classical.choice, Quot.sound]}; and (4)~independent kernel replay via \texttt{lake env leanchecker -{}-fresh Statements.All}. Tables~\ref{tab:lean-map} and~\ref{tab:scope} record the exact declaration map and explicit scope boundaries.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.8cm} >{\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{5.8cm} @{}}
\toprule
\textbf{Paper Result} & \textbf{Statement Spec (\nolinkurl{Statements/FishburnTorusKnots.lean})} & \textbf{Proof Module Declarations (\texttt{PakPrimes/})} \\
\midrule
Definition pinning ($\C\{x\} \leftrightarrow$ \leanid{AnalyticAt}, $p_0, p_1, p_2$, Glaisher $T_k$) &
\texttt{example} checks (lines 55--77) &
\leanid{isConvergentPS_iff_exists_analyticAt}, \leanid{fishburnSeries_coeff_eq_sum}, \leanid{fishburnEulerCoeff_eq_trig} \\
Theorem~\ref{thm:zagier-thm3} (Zagier 2001, Thm.~3 from scratch) &
\leanid{zagier_2001_thm3} &
\leanid{zagier_formal_identity} (\nolinkurl{FishburnTorusKnots.lean}) \\
Theorem~\ref{thm:fishburn-strong} ($\C(x)$ form: Fishburn OGF $P(x)$) &
\leanid{fishburn_ogf_dTrans_over_ratFunc} &
\leanid{fishburnSeries_algebraicIndependent} (\nolinkurl{FishburnTorusKnots.lean}) \\
Theorem~\ref{thm:fishburn-strong} (strong $\C(\{x\})$ form: Fishburn OGF $P(x)$) &
\leanid{fishburn_ogf_stronglyDTrans_over_meromorphicGerms} &
\leanid{fishburnSeries_stronglyDTrans} (\nolinkurl{FishburnStrongDTrans.lean}) \\
Theorem~\ref{thm:torus-knot-strong} (Glaisher $T$-EGF over $\C(t)$ and $\C(\{t\})$) &
\leanid{glaisher_T_egf_dTrans_over_ratFunc}, \leanid{glaisher_T_egf_stronglyDTrans_over_meromorphicGerms} &
\leanid{fishburnEulerSeries_algebraicIndependent}, \leanid{fishburnEulerSeries_stronglyDTrans} \\
Theorem~\ref{thm:torus-knot-strong} ($E_{p,q}(t)$, all $p, q \ge 2$, over $\C(t), \C(\{t\})$) &
\leanid{torusKnot_kernel_euler_dTrans_over_ratFunc}, \leanid{torusKnot_kernel_euler_stronglyDTrans_over_meromorphicGerms} &
\leanid{torusKnotEulerSeries_algebraicIndependent}, \leanid{torusKnotEulerSeries_stronglyDTrans} \\
Theorem~\ref{thm:torus-knot-strong} ($E_{p,q}(-t)$, all $p, q \ge 2$, over $\C(t), \C(\{t\})$) &
\leanid{torusKnot_kernel_alternating_dTrans_over_ratFunc}, \leanid{torusKnot_kernel_alternating_stronglyDTrans_over_meromorphicGerms} &
\leanid{torusKnotPerturbativeSeries_algebraicIndependent}, \leanid{torusKnotPerturbativeSeries_stronglyDTrans} \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Exact theorem-to-declaration map in \texttt{jounih/stokes-vandermonde v3.1.0}~\cite{Helminen2026StokesVandermonde}. Every audited declaration depends strictly on \texttt{[propext, Classical.choice, Quot.sound]}.}\label{tab:lean-map}
\end{table}

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.8cm} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{7.6cm} @{}}
\toprule
\textbf{Mathematical Claim} & \textbf{Verification Level} & \textbf{Precise Boundary / Notes} \\
\midrule
Zagier (2001, Thm.~3) in $\C[[t]]$ and strong D-transcendence over $\C(\{x\})$ (and $\C(x)$) of literal Fishburn OGF $P(x)$ &
\textbf{Formalized in Lean~4} (\texttt{v3.1.0}) &
Unconditional; $P(x) = \sum_{m \ge 0} \prod_{j=1}^m (1-(1-x)^j)$ defined literally in \texttt{PowerSeries $\C$}, and $\C\{x\}$ pinned to \mbox{\texttt{AnalyticAt $\C$ \_ 0}}. \\
Strong D-transcendence over $\C(\{t\})$ (and $\C(t)$) of Glaisher's $T$-EGF and general kernel series $E_{p,q}(\pm t)$ ($\forall p, q \ge 2$) &
\textbf{Formalized in Lean~4} (\texttt{v3.1.0}) &
Applies directly to the trigonometric kernel $\sin(ps)\sin(qs)/\sin(pqs)$; combinatorial $q$-series identification is formalized for the trefoil $(2,3)$ via \leanid{zagier_2001_thm3}. \\
Countable joint strong D-independence over $\cL_{\mathrm{DA}}$ of distinct-product families (all $T(2,2k+1)$) and odd-squarefree coprime families (Theorem~\ref{thm:torus-knot-joint}) &
\textbf{Paper theorem} (not yet in Lean \texttt{v3.1.0}) &
Self-contained paper proof in Section~\ref{sec:joint-torus} via opposite-ray Stokes decoupling, Liouville $2\pi$-periodicity separation, and cyclotomic-basis nonvanishing. \\
Companion $(3+1)$-free poset OGF $Q(x)$ via Maillet--Malgrange (Remark~\ref{rem:3plus1}) &
\textbf{Paper remark only} &
Elementary super-Gevrey lower bound $q_{2m} \ge 2^{m^2}/(2m)!$ combined with classical Maillet--Malgrange~\cite{Maillet1903,Malgrange1989}; not formalized in Lean. \\
Independent alien-derivation argument for $E(t)$ (Remark~\ref{rem:alien-comparison}) &
\textbf{Paper remark only} &
Deduction from the bridge equations of~\cite{CostinGaroufalidis2011,HanLiSauzinSun2021}; included for conceptual comparison only. \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Explicit scope boundaries separating machine-checked Lean~4 theorems in \texttt{v3.1.0} from paper-only remarks.}\label{tab:scope}
\end{table}

\FloatBarrier
\section*{Acknowledgments and AI-Assistance Disclosure}

AI tools---Google Gemini, OpenAI Codex, and Anthropic Claude---assisted with mathematical exploration, adversarial auditing, drafting, and Lean~4 formalization; all formal proofs in \texttt{stokes-vandermonde v3.1.0} are independently verified by the Lean~4 kernel and \texttt{leanchecker}. Independent specialist review---including comments on priority and literature connections---is warmly welcome.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{AdamczewskiDreyfusHardouin2021}
Boris Adamczewski, Thomas Dreyfus, and Charlotte Hardouin,
  \emph{Hypertranscendence and linear difference equations}, Journal of the
  American Mathematical Society \textbf{34} (2021), no.~2, 475--503.

\bibitem{Balser1994}
Werner Balser, \emph{From divergent power series to analytic functions: Theory
  and application of multisummable power series}, Lecture Notes in Mathematics,
  vol. 1582, Springer-Verlag, Berlin, 1994.

\bibitem{BostanDiVizioRaschel2024}
Alin Bostan, Lucia Di~Vizio, and Kilian Raschel, \emph{Differential
  transcendence of {B}ell numbers and relatives: a {G}alois theoretic
  approach}, American Journal of Mathematics \textbf{146} (2024), no.~6,
  1577--1615.

\bibitem{BousquetMelouClaessonDukesKitaev2010}
Mireille Bousquet-M{\'e}lou, Anders Claesson, Mark Dukes, and Sergey Kitaev,
  \emph{$(2+2)$-free posets, ascent sequences and pattern avoiding
  permutations}, Journal of Combinatorial Theory, Series A \textbf{117} (2010),
  no.~7, 884--909.

\bibitem{Costin1998}
Ovidiu Costin, \emph{On {B}orel summation and {S}tokes phenomena for rank-$1$
  nonlinear systems of ordinary differential equations}, Duke Mathematical
  Journal \textbf{93} (1998), no.~2, 289--344.

\bibitem{Costin2009}
\bysame, \emph{Asymptotics and {B}orel summability}, Chapman \& Hall/CRC
  Monographs and Surveys in Pure and Applied Mathematics, vol. 141, CRC Press,
  Boca Raton, FL, 2009.

\bibitem{CostinGaroufalidis2011}
Ovidiu Costin and Stavros Garoufalidis, \emph{Resurgence of the
  {K}ontsevich--{Z}agier series}, Annales de l'Institut Fourier (Grenoble)
  \textbf{61} (2011), no.~3, 1225--1258.

\bibitem{Ecalle1981}
Jean {\'E}calle, \emph{Les fonctions r{\'e}surgentes}, Publications
  Math{\'e}matiques d'Orsay, vol. 81-05, 81-06, 85-05, Universit{\'e} de
  Paris-Sud, Orsay, 1981--1985.

\bibitem{Glaisher1898}
J.~W.~L. Glaisher, \emph{On the {B}ernoullian function}, Quarterly Journal of
  Pure and Applied Mathematics \textbf{29} (1898), 1--168.

\bibitem{GuayPaquetMoralesRowland2014}
Mathieu Guay-Paquet, Alejandro~H. Morales, and Eric Rowland, \emph{Structure
  and enumeration of $(3+1)$-free posets}, Annals of Combinatorics \textbf{18}
  (2014), no.~4, 645--674.

\bibitem{HanLiSauzinSun2021}
Li~Han, Yong Li, David Sauzin, and Shanzhong Sun, \emph{Resurgence and partial
  theta series}, 2021, arXiv:2112.15223.

\bibitem{Helminen2026StokesVandermonde}
Jouni Helminen, \emph{\texttt{stokes-vandermonde}: {F}ormal resurgence and
  differential transcendence in {L}ean~4 (v3.1.0)}, GitHub repository, 2026,
  \url{https://github.com/jounih/stokes-vandermonde}.

\bibitem{Hikami2004IJM}
Kazuhiro Hikami, \emph{Difference equation of the colored {J}ones polynomial
  for torus knot}, International Journal of Mathematics \textbf{15} (2004),
  no.~9, 959--965.

\bibitem{Hikami2004CMP}
\bysame, \emph{Quantum invariant for torus link and modular forms},
  Communications in Mathematical Physics \textbf{246} (2004), no.~2, 403--426.

\bibitem{Klazar2003}
Martin Klazar, \emph{Bell numbers, their relatives, and algebraic differential
  equations}, Journal of Combinatorial Theory, Series A \textbf{102} (2003),
  no.~1, 63--87.

\bibitem{Kolchin1973}
E.~R. Kolchin, \emph{Differential algebra and algebraic groups}, Pure and
  Applied Mathematics, vol.~54, Academic Press, New York, 1973.

\bibitem{LawrenceZagier1999}
Ruth Lawrence and Don Zagier, \emph{Modular forms and quantum invariants of
  $3$-manifolds}, Asian Journal of Mathematics \textbf{3} (1999), no.~1,
  93--108.

\bibitem{Maillet1903}
Edmond Maillet, \emph{Sur les s{\'e}ries divergentes et les {\'e}quations
  diff{\'e}rentielles}, Annales Scientifiques de l'{\'E}cole Normale
  Sup{\'e}rieure (3) \textbf{20} (1903), 487--518.

\bibitem{Malgrange1989}
Bernard Malgrange, \emph{Sur le th{\'e}or{\`e}me de {M}aillet}, Asymptotic
  Analysis \textbf{2} (1989), no.~1, 1--4.

\bibitem{Pak2018}
Igor Pak, \emph{Complexity problems in enumerative combinatorics}, Proceedings
  of the International Congress of Mathematicians (Rio de Janeiro, 2018), vol.
  III, World Scientific, 2018, Expanded version at arXiv:1803.06636,
  pp.~3153--3180.

\bibitem{PakYeliussizov2022}
Igor Pak and Damir Yeliussizov, \emph{On {$D$}-finite and differentially
  algebraic generating functions}, Journal of Combinatorial Theory, Series A
  \textbf{187} (2022), 105571.

\bibitem{Sauzin2016}
David Sauzin, \emph{Introduction to $1$-summability and resurgence}, Divergent
  Series, Summability and Resurgence {I}: Monodromy and Resurgence, Lecture
  Notes in Mathematics, vol. 2153, Springer, 2016, pp.~120--294.

\bibitem{Zagier2001}
Don Zagier, \emph{Vassiliev invariants and a strange identity related to the
  {D}edekind eta-function}, Topology \textbf{40} (2001), no.~5, 945--960.

\bibitem{Zagier2010QMF}
\bysame, \emph{Quantum modular forms}, Quanta of Maths, Clay Mathematics
  Proceedings, vol.~11, American Mathematical Society, Providence, RI, 2010,
  pp.~659--675.

\end{thebibliography}
\end{document}